\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Large prime divisors and the small factors of quadratic values},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ov}{\overline}
\newcommand{\E}{\mathbb E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cA}{\mathcal A}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\ip}{\mathrm i}
\newcommand{\T}{\mathbb R/\mathbb Z}

\newcommand{\cY}{\mathcal Y}
\newcommand{\Proj}{\mathbb P^1}
\newcommand{\Ht}{\operatorname{ht}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\sm}{\mathbin{\sim}}
\newcommand{\asw}{\mathrel{\asymp_{\!o}}}
\newcommand{\ls}{\mathrel{\prec}}
\newcommand{\br}[2]{[#1,#2]_Q}
\newcommand{\detm}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}

\newcommand{\Li}{\lambda}
\newcommand{\pp}{P^+}

\makeatletter
\renewcommand*\l@section{\vskip3pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Large prime divisors and the small factors\\[3pt]
of quadratic values\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F$ be an irreducible integral quadratic and $X<n\le2X$.
Suppose that $F(n)$ has a prime divisor $p$ with
$X^{1+\alpha}<p\le X^{1+\beta}$, where $0<\alpha<\beta<1/35$.
Conditionally on this event the valuations of $F(n)$
at all primes up to $X^{o(1)}$ have the independent local
law up to $o(1)$ in total variation. We may record the
roots and then choose intervals for $n$ and $p$. We give
a power saving for a logarithmic power cutoff. The main
estimate is
\[
  \sum_{1\le h\le H}
   \abs{\sum_{N<p\le2N}\ \sum_{\substack{r\bmod p\\ F(r)\equiv0\bmod p}}
                  e^{2\pi\ip hr/p}}^2
       \ll_{F,\eps} N^{47/24+\eps} H^{1/2}
                        \qquad(1\le H\le N^{1/12}),
\]
also for weighted products in place of primes.
Sieving two integer factors together lets us use a shorter
range of Type~I sums. We apply the resulting estimate to
a divisor cutoff in M\"obius and Liouville sums. In a separate
argument we show that a positive proportion of the values
have a prime factor exceeding $n^{1.35052}$ even on a prescribed
list of small factors with sufficiently small product.
\end{abstract}
\tableofcontents
\section{Observing the factors on two scales}\label{sec:question}

The two values
\[
           12^2+1=5\cdot29,\qquad 17^2+1=2\cdot5\cdot29
\]
have the same largest prime factor. Both arguments give
the root $2$ modulo $5$, and the valuations at $5$ agree.
The valuation at $2$ distinguishes them. If we select
$n^2+1$ by the size of its largest prime factor, what
becomes of the whole list of small factors, including
the choice of root at each prime?

\subsect{A prime larger than the argument}
Fix
\[
 F(x)=Ax^2+Bx+C\in\Z[x],\qquad A>0,\quad
                          \Delta_F=B^2-4AC\ \text{nonsquare}.
\]
Write $\cR(k)$ for the roots of $F$ modulo $k$, represented
in $[0,k)$, and $\rho(k)$ for their number. In particular
$\cR(1)=\{0\}$. Throughout the paper $p,q$ denote primes
unless indicated otherwise.
For a positive integer $X$ take $n$ uniformly on the integers
of $(X,2X]$. Fix $0<\alpha<\beta<1/35$ and let
\[
   \cP=(X^{1+\alpha},X^{1+\beta}]\cap\{\text{primes}\},\qquad
   E=\{p\mid F(n)\text{ for some }p\in\cP\},\qquad
   b(J)=\sum_{p\in J\cap\cP}\frac{\rho(p)}p .
\]
On $E$, for $X$ large, the prime $p$ is unique and equals
the largest prime factor $\pp(F(n))$, by the size of $F(n)$.
For $y\ge2$ observe the list
\begin{equation}\label{eq:list}
 Z(n)=\big((j_q,n\bmod q^{j_q}):q\le y\big),
                                  \qquad j_q=v_q(F(n)).
\end{equation}
Let $\nu$ be the law obtained by using independent Haar
uniform arguments $n_q\in\Z_q$ in these coordinates.
Thus the coordinates at different primes are independent.
At a given prime one first takes a single argument $n_q$
for all powers. At depth zero there is just one label.

\begin{thm}\label{th:law}
Put $\delta(b)=(1-35b)/60$. For every $\eps>0$,
\begin{equation}\label{eq:mass}
 \Prob(E)=b(\R)+O_{F,\alpha,\beta,\eps}(X^{-\delta(\beta)+\eps})
                     =\log\frac{1+\beta}{1+\alpha}+o(1).
\end{equation}
For $2\le y=X^{o(1)}$,
\begin{equation}\label{eq:law}
 \sum_z\sup_{I,J}
 \abs{\Prob(Z=z,\ n\in I,\ E,\ p\in J)
                    -\nu(z)\frac{|I|}{X}b(J)}=o(1),
\end{equation}
where $I\subseteq(X,2X]$ and $J\subseteq\R$ are intervals,
$|I|$ is length and $\nu(z)=\nu(\{z\})$. In particular
\[
 \tv(\cL(Z\mid E),\nu)=o(1).
\]
For $2\le y\le(\log X)^a$ with $a>0$ fixed, both errors
in the last two assertions are
\begin{equation}\label{eq:power}
       \ll_{F,\alpha,\beta,a,\eps}
            X^{-\gamma+\eps},\qquad
             \gamma=\frac{1-35\beta}{60+35\max(1,a)} .
\end{equation}
\end{thm}

For instance $\alpha=1/200$, $\beta=1/100$ and $a=2$
give $\gamma=1/200$. On $n^2+1$ the local valuations
at two are zero and one with equal probabilities. Hence
\begin{equation}\label{eq:trunc}
 \abs{\E\left((-1)^{\sum_{q\le y} v_q(n^2+1)}\,\bigm|\,E\right)}
                \ll_{\eps} X^{-1/200+\eps}
          \qquad(2\le y\le(\log X)^2)
\end{equation}
for those $\alpha,\beta$. The sign of the remaining cofactor
is still needed for the full Liouville function.

We use total variation distance $\tv$ equal to half the
sum of absolute differences for discrete probabilities.
The supremum in \eqref{eq:law} is inside the sum. One can
decide which interval of arguments and which interval of
large primes to test \emph{after} reading the list. Only
the list is compared in total variation. On replacing
$\log_X p$ by a continuous variable, the conditional
reference for this variable is
\[
    \frac{\ind_{1+\alpha<t\le1+\beta}}{\log((1+\beta)/(1+\alpha))}
                     \frac{\dd t}{t}.
\]
Indeed $\rho(p)=1+\chi(p)$ off the primes of $2A\Delta_F$,
where $\chi$ is the primitive quadratic character of
$\Q(\sqrt{\Delta_F})$. Partial summation and the prime
number theorem in fixed progressions give this comparison
uniformly on intervals, and the second equality
in \eqref{eq:mass}. We keep the actual primes in the
estimates with a power saving.

\subsect{Other observations and larger primes}
We prove three variants. In Section~\ref{sec:local} we
allow small factors of several polynomials evaluated at
the same $n$, as well as ordered tuples of distinct large
primes of product at most $X^{1+\beta}$. In the second
case we count every choice of the tuple.

For primes much further beyond $X$ we give a lower bound
on a single prescribed list. For example, take $F(n)=n^2+1$.
For some $\sigma>0$ and all $X$ sufficiently large, prescribe
any locally possible list in \eqref{eq:list} with
\[
                 y\le X^\sigma,\qquad \prod_{q\le y}q^{j_q}\le X^\sigma .
\]
Then the list occurs and among the arguments with that
list the proportion satisfying $\pp(n^2+1)>n^{1.35}$
lies strictly between $1/850$ and $0.665$. We obtain
no asymptotic formula at this threshold.

The proof of Theorem~\ref{th:law} runs from the roots
of the congruence in Sections~\ref{sec:roots}--\ref{sec:bounds}
to a count on the original interval in
Sections~\ref{sec:moving}--\ref{sec:counting}. The local
comparison in Section~\ref{sec:local} uses a sum of
errors over small moduli. For the bound on each list
we instead sieve the argument and the divisor together
in Sections~\ref{sec:sifted}--\ref{sec:removal}. A count
of pairs of large primes in Section~\ref{sec:correlations}
connects the two arguments.

\section{Correlations of the large prime factors}\label{sec:scope}

Normalize the logarithm of each prime by the logarithm
of the value, writing $t_p(n)=\log p/\log F(n)$. For
$\mathbf t\in(0,\infty)^h$ put $s=\sum_i t_i$, $r_i=2t_i$
and $a=2s-1$. Thus the $r_i$ are the sizes on a logarithmic
scale with base $X$, up to $O_F(1/\log X)$ on our tuples.
Put
\[
  b=b(a)=\max\{(1-a)/3,\,2/5-2a\},\quad
  D_*=D_*(a)=\max\{1/2,\,4(1-2a)/7\}.
\]
Define $\mathcal U_h$ as the union of the regions given by
\begin{align}
  &s<18/35,\label{eq:pd1}\\
  &a>0,\quad a<\sum_{i\in A_0}r_i<b
       \quad\text{for some }A_0\subseteq\{1,\ldots,h\},
                                                        \label{eq:pd2}\\
  &\begin{gathered}
    0<a<1/7,\qquad
    a<r_i,r_j<2b,\qquad \sum_{\ell\ne i,j} r_\ell<b,\\
    \min(1/2+a,\,a+\min(r_i,r_j))<D_*
                         \quad\text{for some }i\ne j .
    \end{gathered}                                      \label{eq:pd3}
\end{align}
For example $(1/8,97/200)$ has sum $0.61$ and satisfies
\eqref{eq:pd2}. This second region extends to sums
arbitrarily close to $5/8$ from below. Neither of the
first two regions contains $(0.258,0.258)$ or $(0.22,0.305)$.
Both pairs satisfy \eqref{eq:pd3}. In particular
for equal coordinates with $h=2$ we reach $s<31/60$.

Let $P$ be any fixed nonconstant integral polynomial,
squarefree over $\Q$. Define $Z_P$ as in \eqref{eq:list}
with $P$ in place of $F$, and write $\nu_P$ for the
corresponding local law. Use $P$ equal to the product
of the distinct irreducible factors to observe several
polynomials at once, as explained in
Section~\ref{sec:local}.

\begin{thm}\label{th:pd}
Let $g$ be continuous with compact support in $\mathcal U_h$,
extended by zero. Put
\[
  L_g(n)=\sum_{\substack{p_1,\ldots,p_h\mid F(n)\\
                               \text{pairwise distinct}}}
                  g(t_{p_1}(n),\ldots,t_{p_h}(n)),\qquad
  B_g=\int_{\mathcal U_h}g(\mathbf t)\prod_{i=1}^h\frac{\dd t_i}{t_i}.
\]
The tuples are ordered. For $2\le y=X^{o(1)}$,
\begin{equation}\label{eq:pd}
 \sum_z\sup_{I\subseteq(X,2X]}
 \abs{\frac1X\sum_{\substack{n\in I\cap\Z\\Z_P(n)=z}}
      L_g(n)-\nu_P(z)\frac{|I|}{X}B_g}=o(1),
\end{equation}
where the supremum is over intervals. The same holds for
indicators of boxes with closure in $\mathcal U_h$.
\end{thm}

The integral is the correlation formula of the
Poisson--Dirichlet law of parameter one on this region.
For uniform integers see Billingsley \cite{Bill} and
Arratia, Kochman and Miller \cite{AKM}. Bharadwaj and
Rodgers \cite[Proposition~3 and Lemma~8]{BR} obtain it
in terms of a level of distribution. Applied directly
to an irreducible quadratic their general result gives
$s<1/2$ for the unconditioned correlations. Our first
region uses a second moment for roots with several marked
factors. The second uses a subproduct in the Type~II range
of \cite[Proposition~2.2]{Triangle}. The third applies
the simultaneous sieve of Section~\ref{sec:orders}
to two prescribed positions, with orders adapted to
their sizes. We do not obtain a new level
for arbitrary coefficients. In particular three sizes
near $1/3$ are beyond the region even when only two
of the primes are marked.

\subsect{Earlier work on the two scales}
For binary quadratic forms, \cite{Forms} gives a joint
limit for the small factors and the whole ranked list of
normalized logarithms on almost all lines in a growing
family. In the present problem we fix one polynomial.
We restrict the region of the correlations and retain
the dependence of the tests on the small factors.

The independent local model for small prime factors goes
back to Kubilius \cite{Kubilius}. For a transfer to
sieve sequences see Gorodetsky \cite[Theorem~2.3]{Gorodetsky}.
Ford \cite[Theorem~1]{FordShift} treats the small factors
of shifted primes under a distribution hypothesis.
For polynomial values the coupling in \cite{Delete}
permits deletion of factors. We use the comparison for
tests selected by the list in
\cite[Proposition~11.1]{Saddle}. The new arithmetic input
for Theorem~\ref{th:law} is a sum of congruence errors
in the presence of the large prime. Its proof must allow
intervals chosen separately at each root of each small
modulus.

Duke, Friedlander and Iwaniec \cite{DFI} and T\'oth
\cite{Toth} proved equidistribution of the quadratic roots
at prime moduli for the two signs of the discriminant.
For varying polynomials see Grimmelt and Merikoski
\cite[Theorem~1.2]{GQ}. At integer moduli, for roots of
$x^2-D$ with $D>1$ squarefree, see Marklof and Welsh
\cite{MW}, Li and Welsh \cite{LW} and Krishnan
\cite{Krishnan} for results at the much finer scale
of the mean spacing.

The power saving of \cite[Theorem~1.1]{Neighbors} at
prime moduli gave an error $O_{F,\eps}(N^{55/56+\eps})$
on arcs. In \cite[Theorems~1.1, 1.3 and 2.1]{Arcs} we
kept the frequencies together to obtain a relative
asymptotic for arcs of length $N^{-1/38+\eps}$ and
to count prime divisors up to $X^{38/37-\eps}$.
Here the lengths and the upper limit become
$N^{-1/36+\eps}$ and $X^{36/35-\eps}$. The exponent
$1/12$ for differences of two roots or for an average
over translates is unchanged. The improvement in the
first two exponents comes from the sieve. We leave two
integer factors free and apply inclusion--exclusion to
both at once. At the end we can choose which factor
to keep free according to the sizes \emph{after} division.
This puts the whole calculation within a shorter range
of the estimate with one arbitrary coefficient. It also
allows weights coupling different factors at a common
prime.

The lower bound at $1.35$ starts from the different
estimates in \cite{Triangle}, including the divisor
switch and the sieve of Wu and Peng \cite{WP}.
There the restriction on the argument could be one
progression of small modulus. The product of the
moduli needed to impose an entire list as in
\eqref{eq:list} can exceed any fixed power of $X$.
Section~\ref{sec:sifted} deals with this by forming a
single local exclusion at primes involved in both sieves.
For the upper bound at $1.35$ we will need majorants at
exponents beyond $3/2$. The divisor switch, its smooth
factor version for total exponents below two and the
upper sieve constant for $5/4<\alpha<3/2$ go back
to Wu and Peng \cite[Theorem~2, Proposition~3.2 and
(5)]{WP} for $n^2+1$. We give the form needed for
quadratics of varying height in Section~\ref{sec:joint}.

\section{Quadratic roots on the circle}\label{sec:roots}

Write $e(t)=\exp(2\pi\ip t)$. For an interval
$I\subseteq(N,2N]$ set
\[
  S_h(F,I)=\sum_{p\in I}\sum_{r\in\cR(p)}e(hr/p),
                       \qquad h\in\Z .
\]
Our analytic result measures these sums together, with
no average over $F$ or the endpoints of $I$.

\begin{thm}\label{th:root}
Uniformly in $I$ and $1\le H\le N^{1/12}$,
\begin{equation}\label{eq:ms}
        \sum_{1\le |h|\le H}|S_h(F,I)|^2
                 \ll_{F,\eps} N^{47/24+\eps}H^{1/2}.
\end{equation}
\end{thm}

For a list of positions $x_i=r/p$ occurring here write
$D(L)=\sum_i(\ind_{x_i\in L}-|L|)$, with $L$ an arc of
$\T$. A second list $x'_j$ can use another fixed quadratic
and another interval in $(N,2N]$. The lists can also
coincide.

\begin{cor}\label{cor:arcs}
With $\ell=|L|$ and implied constants depending on the
polynomials and $\eps$, we have
\begin{align}
  |D(L)|&\ll N^{47/48+\eps}\ell^{1/4}
                       &&(N^{-1/36}\le\ell\le1),\label{eq:arc}\\
  \int_{\T}|D(t+L)|^2\dd t
       &\ll N^{47/24+\eps}\ell^{3/2}
                       &&(N^{-1/12}\le\ell\le1),\label{eq:rms}\\
  \abs{\sum_{i,j}(\ind_{x_i-x'_j\in L}-\ell)}
       &\ll N^{47/24+\eps}\ell^{1/2}
                       &&(N^{-1/12}\le\ell\le1).\label{eq:pairs}
\end{align}
\end{cor}

For the full dyadic interval the mass is asymptotic to
$N/\log N$. Thus \eqref{eq:arc} gives a relative power
saving down to $\ell=N^{-1/36+\eta}$ for fixed $\eta>0$.
The corresponding threshold is $N^{-1/12+\eta}$ for
the mean square over translates and for differences of
two roots. These comparisons use the observed masses
in the main terms. We will apply a version of
\eqref{eq:ms} to a different question. For $p>2X$ the
condition $p\mid F(n)$ for $n$ in a prescribed interval
$I_0\subseteq(X,2X]$ asks for a root in $I_0/p$.
As $p$ varies, both endpoints move. In particular
\eqref{eq:rms} by itself is insufficient.

\subsect{Conventions}
We give proofs allowing the height
$\Ht(F)=\max(|A|,|B|,|C|)$ to be $N^{o(1)}$, always with
nonsquare discriminant. This uniformity concerns estimates
for roots and counts relative to their local densities.
The polynomial in Theorem~\ref{th:law} is fixed.
Write $U\ls V$ if $|U|\ll_\eps N^\eps V$ for every $\eps>0$,
and $U\asw V$ for both comparisons of positive quantities.
In counts with $X$ as the main parameter use the analogous
notation in $X$. All numbers of factors, exponents in
divisor bounds and numbers of tests are fixed. Constants
may depend on them. We write $m\sm M$ for a dyadic range
$M\le m<2M$ and allow changes of endpoint conventions.

\begin{lem}\label{lem:space}
In a circular interval of length $1/N$ there are $\ls1$
pairs $(k,r)$ with $N<k\le2N$, $r\in\cR(k)$ and $r/k$
in that interval. If the positions $x_i$ come from these
pairs with multiplicities and weights $w_i$ of size $\ls1$
per pair, then for every $T\ge1$
\begin{equation}\label{eq:ls}
       \sum_{|h|\le T}\abs{\sum_i w_i e(hx_i)}^2
                                    \ls N(N+T).
\end{equation}
\end{lem}

\begin{proof}
Use the bases recalled in Section~\ref{sec:lifting}.
Each fraction is within $N^{-1+o(1)}$ of $z_2/(Au)$
with $u\asw\sqrt N$, $z_2$ coprime to $u$. Distinct
fractions of this form are separated on the line by
at least $N^{-1-o(1)}$. We use only a bounded number
of translates of the arc, since $0\le r/k<1$.
For given $u,z_2$, the choice of the other entry $t$
of the first column satisfies $tz_2\equiv1\bmod u$,
$|t|\ls\sqrt N$. This leaves $\ls1$ matrices and forms,
each determining its pair. The root count $\rho(k)\ls1$
is also recalled below.

For a trigonometric polynomial $P$ of degree at most $T$,
bound $\sup|P|^2$ on each interval of length comparable
to $1/N$ of a partition by its average plus the integral
of $2|P P'|$ there. Thus
\begin{equation}\label{eq:dual}
       \sum_i |P(x_i)|^2\ls(N+T)\norm{P}_2^2
\end{equation}
by Parseval and Cauchy's inequality. Duality gives
\eqref{eq:ls} since $\sum_i|w_i|^2\ls N$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:arcs} assuming Theorem~\ref{th:root}]
Use blocks $H/2<|h|\le H$. The nonconstant Fourier
coefficients of the interval are $O(\min(\ell,1/H))$.
For \eqref{eq:rms}, apply Parseval, using \eqref{eq:ms}
up to $N^{1/12}$ and \eqref{eq:ls} above. The first
bounds are largest at $H\asymp1/\ell$, and the tail
costs $\ls N^{2-1/6}$. For \eqref{eq:pairs} smooth the
arc by a smooth probability kernel supported within
$1/N$ of zero. The change costs $\ls N$ by
Lemma~\ref{lem:space}. Apply Cauchy's inequality to
the two frequency lists with one factor $\min(\ell,1/H)$.
The kernel contributes $O((1+H/N)^{-2})$ and the
tail above $N^{1/12}$ is now $\ls N^{2-1/12}$.

For \eqref{eq:arc}, take $b=N^{-1/36+\epsilon'}$ with
$\epsilon'>0$ arbitrarily small. Convolve with a smooth
probability kernel of radius $b$ and bound the change
by smooth positive bumps at the endpoints of height
$O(1)$ and width $O(b)$. The constant terms of the bumps
cost $\ls Nb$. Frequencies above $N^{1/36}$ are negligible
by rapid decay, choosing its order in terms of $\epsilon'$.
By Cauchy's inequality the other terms in each block
cost
\[
       \ls N^{47/48}H^{3/4}\min(\ell+b,1/H).
\]
Its maximum is $\ll N^{47/48}(\ell+b)^{1/4}$. This proves
\eqref{eq:arc} on decreasing $\epsilon'$. The argument
also works with the weights below, using their absolute
values for the endpoint bumps.
\end{proof}

\section{Weights on several factors of the modulus}\label{sec:lists}

For a frequency bound $H$ we will use a stopping height $Y$
and a prime cutoff $z$ given by
\begin{equation}\label{eq:Y}
     1\le H\le N^{1/12},\qquad
     Y=N^{1/24}H^{-1/2},\qquad z=(2N)^{1/3}.
\end{equation}
The number $z$ ensures that there are at most two prime
factors above it. The quantity $Y$ will be the saving in
the square sum.

\subsect{The data}
Fix a positive integer $s$. Take all factorizations
\begin{equation}\label{eq:rows}
  N<k=m_0d\le2N,\qquad d=d_1\cdots d_s,\qquad
   m_0\le\sqrt{2N}\,Y^{-3/7},\qquad r\in\cR(k).
\end{equation}
Let $\theta_0=r\bmod m_0$. Write $d_i=u_i v_i$ with
$u_i$ supported on primes up to $z$ and all prime factors
of $v_i$ larger than $z$. We include $1$ in both ranges.
Use weights
\begin{equation}\label{eq:weights}
  w=\alpha(m_0,\theta_0)
    \prod_{p^e\Vert d}
     f_p\big(v_p(d_1),\ldots,v_p(d_s),r\bmod p^e\big).
\end{equation}
Require $|\alpha(m_0,\theta_0)|\ls1$ and
$|f_p|\le(1+e)^{C_1}$ for fixed $C_1$. For $p>z$ and
$e=1$ the value must depend only on $p$ and the index $i$
with $p\mid d_i$. Write this value as $G_i(p)$ and assume
that the total variation of each $G_i$ along the primes
in $(z,2N]$ is $\ls1$. These assumptions are uniform
in all the data. In particular any fixed divisor bound
on $\alpha$ is allowed.

We permit a fixed number of tests of either kind below.
\begin{enumerate}
\item Compare $\prod_i d_i^{a_i}u_i^{b_i}$ with a positive
function of $(m_0,\theta_0)$, using fixed real exponents
and any endpoint conventions.
\item Impose an arbitrary condition on the numbers of prime
factors of the individual $u_i,v_i$, counted both with
and without multiplicity.
\end{enumerate}
All choices are independent of the frequency. Thus one
can require prime factors in specified positions, order
them, prescribe intervals according to $\theta_0$ and
exclude common prime factors. The weights on prime powers
in \eqref{eq:weights} can couple several $d_i$.

\begin{thm}\label{th:labels}
Under \eqref{eq:Y}--\eqref{eq:weights}, for
$\Ht(F)=N^{o(1)}$,
\begin{equation}\label{eq:energy}
       \sum_{1\le |h|\le H}\abs{\sum w e(hr/k)}^2
                         \ls N^2/Y.
\end{equation}
\end{thm}

Taking $m_0=1$, $s=1$, $f_p=1$ and requiring $d_1$ to be
prime proves Theorem~\ref{th:root}. A different application
takes $s=2$ and the weight $\Li(d_1)\mu(d_2)$, with the
Liouville and M\"obius functions on different factors.
In particular no choice of the smaller of $d_1,d_2$ as
the arbitrary factor is required. The cap for $m_0$
is at least $N^{27/56}$ throughout. With $m_0\le N^{27/56}$
the proof of Corollary~\ref{cor:arcs} works on a common
list at all frequencies. The weights there are $w_i$ for
individual points and $w_i\ov{w'_j}$ for pairs. Taking
absolute values preserves the hypotheses, including
the variation bound.

\subsect{Two analytic estimates}
For $m\sm M,d'\sm D$, $K=MD\asymp N$, write
$a(m,r)$ for a coefficient of size $\ls1$ depending only
on $m$ and $r\bmod m$, and $b(d',r)$ similarly.
For each $(m,r\bmod m)$ allow an interval $I_{m,r}$.
Take
\[
  \Phi(t)=\sum_{1\le|h|\le H}c_h e(ht),\qquad
                         \sum_h|c_h|^2\le1 .
\]
With $r$ ranging over $\cR(md')$ define
\begin{align}
  \cA(\Phi)&=\sum_{m,d',r} a(m,r)\ind_{I_{m,r}}(d')
                                \Phi(r/(md')),\label{eq:I}\\
  \cB(\Phi)&=\sum_{m,d',r} a(m,r)b(d',r)
                                \Phi(r/(md')).\label{eq:II}
\end{align}

\begin{prop}\label{prop:forms}
We have the bounds
\begin{align}
 |\cA(\Phi)|&\ls K/\sqrt Y
                        &&(M\ll\sqrt K\,Y^{4/7}),\label{eq:Ib}\\
 |\cB(\Phi)|&\ls K/\sqrt Y
                        &&(Y\ll M\ll K^{1/3}).\label{eq:IIb}
\end{align}
\end{prop}

We call the two estimates Type~I and Type~II, respectively.
The version of \cite[Proposition~4.1]{Arcs} allowed
$M\ll\sqrt K\,Y$ in Type~I, with
\[
  Y=\min\{N^{1/24}H^{-1/2},
       \max(N^{1/28}H^{-3/7},N^{1/30}H^{-4/15})\}.
\]
It applies to a full arbitrary shorter factor in the
two-factor problem. We will give up part of that range
in \eqref{eq:rows}. The reason for the exponent $4/7$
in \eqref{eq:Ib} is that the fourth moment of the
one-variable sum permits this much at the full height
\eqref{eq:Y}. The next section needs at least $1/2$
in place of $4/7$ even for prime moduli.

\section{Sieving two integer factors together}\label{sec:orders}

We deduce Theorem~\ref{th:labels} from
Proposition~\ref{prop:forms}. By duality we need
\begin{equation}\label{eq:dualgoal}
                   \abs{\sum w\Phi(r/k)}\ls N/\sqrt Y .
\end{equation}
We have $\ls1$ weighted factorizations per $k,r$ by
the divisor bound for any fixed number of factors.
For bounded $Y$ use \eqref{eq:dual} and Cauchy's inequality.
Assume $Y>2$.

\subsect{Separating two lists}
When we use Type~II, a comparison between real data on
the two sides costs a logarithm. Rank the union, with equal
ranks for equal values. Expand the test on the difference
of ranks in Fourier series on a cycle with length between
twice and four times the number of entries plus two.
The absolute sum of coefficients is logarithmic by
the geometric progression bound. The two characters of
the ranks separate. All lists have polynomial length
and a bounded number of such tests suffices. For example
after distributing the variables between two sides each
monomial comparison separates on dividing by the product
on the side carrying $(m_0,\theta_0)$. We can do this
before collecting terms. On either side each integer
and its root have $\ls1$ extra labels by the divisor bound.
These arguments only reduce $r$ modulo factors of $k$.
No coprimality of the two factors is used.

\subsect{Extracting whole prime powers}
If $Y\le m_0\le z$, apply Type~II with this short factor,
summing over dyadic sizes and separating the tests.
In the remaining cases put $t=m_0$ if $m_0<Y$ and $t=1$
if $m_0>z$. Write $u=\prod_i u_i$, $v=\prod_i v_i$.
We may discard the terms with $p^e\Vert u$, $e\ge2$,
$p^e>z/Y$. Indeed
\[
   \sum_{\substack{p^e>B_0\\e\ge2}}\frac1{p^e}\ll B_0^{-1/2}
                                              \qquad(B_0\ge1)
\]
by summing geometric series for $p\le\sqrt{B_0}$ and
bounding the rest by the sum of inverse squares.
Since $\norm\Phi_\infty\le\sqrt{2H}$ and $\rho(k)\ls1$,
the cost is $\ls N\sqrt{HY/z}\ll N/\sqrt Y$.

If $tu\ge Y$, take the primes of $u$ in decreasing
order. Include the whole power of each, with the
valuations in all $s$ positions. Stop at the first
product $b$ with $tb\ge Y$. Then $b\le z$. The first
prime power is at most $z$ by the deletion above.
If there is another step, the last prime is itself
less than $Y$ and its power is at most $z/Y$, using
$Y^2<z$ for exponent one. The preceding product is
less than $Y$.

Take the short factor to be $b$ if $b\ge Y$ and
$tb$ otherwise. In the latter case $tb<Y^2$. The
stop at the last prime $p$ is specified by
\[
     tb/p^{v_p(b)}<Y\le tb,\qquad
                  P^-(b)>P^+(u/b),
\]
with $P^-(1)=\infty$ and $P^+(1)=1$.
All the data of any one prime of $d$ are on the
same side. The numbers of distinct prime factors
and the counts with multiplicity add across the
split in each position. Fix these counts on each
side in $(1+\log N)^{O_s(1)}$ ways. The deletion
condition on $u$ is checked on each side separately.
Type~II now applies.

\subsect{Representing the remaining primes}
Suppose $tu<Y$. Then $v>z$ since
$d\ge\sqrt{N/2}\,Y^{3/7}$, $u<Y$ and $Y\le N^{1/24}$.
As $v\le z^3$, it has one or two prime factors counted
with multiplicity. Two are possible only when $m_0<Y$,
and in this case $m_0u<Y$. Fix the number in each position.
We can extend the weights at a repeated prime $p>z$ by
the product of the two single weights, counting occurrences
as distinct for the count tests. The change costs
$\ls N\sqrt H/z$ by summing $p^{-2}$, \emph{after} the
roughness condition below has been imposed.

In the two-prime case write $v=j_1 j_2$ with both
$j_i>z$. Assign each to its prescribed position.
Use $j_1\le j_2$ only if the positions coincide.
Impose $P^-(j_1j_2)>z$. Both integers are then prime.
For the one-prime case in position $i$, extend $G_i$
between primes with the same bound on variation. Use
\begin{equation}\label{eq:onetwo}
  \ind_{\{v\ {\rm prime}\}}G_i(v)=
   \ind_{P^-(v)>z}
   \left(G_i(v)-
           \sum_{\substack{j_1j_2=v\\z<j_1\le j_2}}G_i(j_1j_2)\right)
                                     \qquad(z<v\le z^3).
\end{equation}
Every rough composite here occurs once in the subtraction,
including squares. Use all the original tests on $v$
in that subtraction with the prescribed one-prime counts.
In the term with one integer set $j_1=v$.
Remove the functions $G_i$ by integrating half-line
tests, at cost $\ls1$. Thus one or two integer variables
remain, each $>z$, with the sole prime restriction
$P^-(\prod_i j_i)>z$.

\subsect{The second stop}
For each of these integers give the prime $p\le z$
the index of the integer in which it is tested.
Order the pairs $(p,i)$ by decreasing $p$, then
increasing $i$. Expand the product of $1-\ind_{p\mid j_i}$
in this order, stopping a term when its selected
pairs first give
\begin{equation}\label{eq:last}
       tub\ge Y,\qquad
       b=\prod_i b_i,\qquad
       b_i=\prod_{(p,i)\ {\rm selected}}p.
\end{equation}
Here the $b_i$ are squarefree, and may share a prime.
The sign is $\prod_i\mu(b_i)$. Put $j_i=b_i l_i$.

On stopping at $(p,i)$ we have $tub/p<Y$. The unexpanded
factors specify
\[
                 P^-(l_j)\ge p\quad(j\le i),\qquad
                 P^-(l_j)> p\quad(j>i).
\]
Indeed the prime $p$ can still be tested in a later
position, and cannot have been selected there.
For example, stopping at $(p,1)$ does not allow $p\mid l_2$,
but $p\mid l_1$ is permitted. Smaller primes have not
yet been selected anywhere. These conditions together
with the last selected pair and \eqref{eq:last} describe
exactly the truncated expansion. If $b\ge Y$ use $b$
as the short factor. Either the first choice suffices
and $b\le z$, or the last prime and preceding product
are each $<Y$. If $b<Y$, use $tub<Y^2$.
In both cases Type~II applies with the $b_i$ together
and the $l_i$ together on opposite sides. The $u_i$
remain together, and so do all the original weights
at small primes. These weights are evaluated at the
$u_i$, even though the integers in the expansion
may now have extra small factors. All order and size
conditions are comparisons of the kind treated above.

\subsect{Choosing the free integer}
In a term completed before the stop we have $tub<Y$.
At one position the outer factor $m=m_0ub$ is either
$<Y$ or $<m_0Y\le\sqrt{2N}\,Y^{4/7}$. At two positions
$t=m_0$, and we take
\begin{equation}\label{eq:decisive}
         m=m_0ub\min(l_1,l_2)
                      \le\sqrt{k\,m_0ub}<\sqrt{2NY}.
\end{equation}
Keep the larger of $l_1,l_2$ free, breaking a tie by
the index. Ordering $j_1,j_2$ before division would
not suffice. For example take $j_1=3a-1,j_2=3a$
with $a$ large, $b_1=1,b_2=3$, $m_0=u=1$,
$N=6a^2$ and $H=1$. Both $j_i$ exceed $z$ and
$3<Y$ for all sufficiently large $a$. The term is
present in the expansion, where primality is no longer
required. It leaves $l_1=3a-1$ and $l_2=a$, so $l_1$
is the larger free integer.

All restrictions now give intervals on the free
integer. The weights and the choice of interval can
depend on the other factors and the reduction of $r$
on their product. Enumerate these data separately
for each $m,r\bmod m$, padding with zero coefficients.
There are $\ls1$ choices per label. Use Type~I on
each resulting list, subdividing the lengths dyadically.
This proves \eqref{eq:dualgoal} and hence
Theorem~\ref{th:labels} subject to Proposition~\ref{prop:forms}.

\section{Analytic estimates before the choice of parameters}\label{sec:lifting}

Here we specify the estimates used from
\cite[\S\S5--8]{Arcs}. We need them before choosing the
stopping height, and with the subpower height convention
of \cite[Appendices~A--E]{Triangle}. We give the changes
for this uniformity. In particular we use no bound
depending on a fundamental unit of size $N^{O(1)}$.

\subsect{Representatives and labels}
Write $Q$ for an integral binary quadratic form of
discriminant $\Delta_F$ and $\br vz=Q(v+z)-Q(v)-Q(z)$.
For $d'>0$, $n_0\in\cR(d')$, take bases
$\gamma=(v,z')\in\SL_2(\Z)$ satisfying
\[
  Q(v)=d',\qquad \br v{z'}=2An_0+B,\qquad
                  Q(z')=AF(n_0)/d'.
\]
Here and below $v=(t,u)^t$, $z'=(z_1,z_2)^t$.
By \cite[(A.1)--(A.3) and Appendix~D]{Triangle}
there is a list of $\ls1$ forms of height $\ls1$ and
smooth degree-zero weights on $v$, of total weight one
for each $d',n_0$, such that
\begin{equation}\label{eq:basis}
   u\asw\sqrt{d'},\quad |v|\ls\sqrt{d'},\qquad
             \abs{\frac{z_2}{Au}-\frac{n_0}{d'}}\ls1/d'.
\end{equation}
All fixed order derivatives on unit directions cost
$\ls1$. For $d'\ge N^{c}$ with
any fixed $c>0$ the tests on the bases are
\[
    \br v{z'}\equiv B\bmod 2A,\qquad A\mid Q(z'),\qquad
                          0<z_2/u<A .
\]
Indeed the last test is equivalent to $0\le n_0<d'$
by \eqref{eq:basis}. A disagreement would give
$d'\mid F(j)$ for some $|j|\ls1$, impossible by height
and irreducibility. The same representation holds
with $d'$ replaced by the full modulus. These are the
bases used in Lemma~\ref{lem:space}.

On $\Proj(\Z/l\Z)$, the primitive pairs modulo units,
let $\cY_l$ be the points on which $Q$ vanishes modulo $l$.
Both $|\cY_l|$ and $\rho(l)$ are $\ls1$ for $l$ of
polynomial size. Use \cite[(2.1) and Appendix~A]{Triangle}
on the two charts, or bound the number of square roots of
$\Delta_F$ at a prime power and allow the losses from the
leading coefficient at the bad primes. For a lift
$r=n_0+d'i$ we have $Q(z'+Aiv)=AF(r)/d'$.
Thus $r\bmod md'$ corresponds exactly to
$\xi\in\cY_{Am}$ with $\gamma^{-1}\cdot\xi=(Ai:1)$,
$i\bmod m$. The label of $r$ modulo $m$ is determined
by $Q,m,\xi$ alone, by \cite[Lemma~3.1]{Neighbors}.
To see this, for $\xi=[w]$ choose $v'$ with
$\det(v',w)=1\bmod Am$. For $Q=[a_1,b_1,c_1]$ use
\[
 a_1v'_1w_1+b_1v'_2 w_1+c_1v'_2 w_2+(b_1-B)/2\bmod Am.
\]
The expression is unchanged by scaling $w$ by a unit
and changing $v'$ accordingly, since $Q(w)=0\bmod Am$.
On a lifted basis it is $Ar\bmod Am$. We write
$a^*(m,\xi)$ for the coefficient read at this label,
zero if it is unavailable.

\subsect{Small factors}
The bounds of \cite[(6.1), (6.3), (6.4)]{Arcs}, with
the above notation, are
\begin{align}
  |\cA(\Phi)|/K&\ls\sqrt H(M^2 K^{-1/4}+MH/K),\label{eq:tiny}\\
  |\cB(\Phi)|^2/K^2&\ls M^{-1}+H M^2D^{-1/4}+H^3/K^2
                         &&(M\le K^{7/96}),\label{eq:small}\\
  |\cB(\Phi)|^2/K^2&\ls M^{-1}+H(1+H/M)^{10}(M^2/D)^{1/4}
              &&(K^{7/96}\le M\le K^{1/5}).\label{eq:kernel}
\end{align}
In \eqref{eq:tiny} it suffices to take $M\le Y$.
We recall where uniformity in $F$ enters.

For \eqref{eq:tiny} use the representatives of the full
modulus as in \cite[Proposition~4.1]{Neighbors}. Replace
$e(hr/k)$ by $e(hz_2/(Au))$ at cost $\ls H/K$ per term.
For each $m$ put $l=2Am$ and write $u=u_0 U$ with $u_0$
supported on primes of $l$, $(U,l)=1$. On a class
$t\bmod lu_0$ all finite data are fixed for each of the
$A$ choices of completion modulo $Av$. Indeed choose
$z_2\bmod lu_0$ lifting $\ov t\bmod u_0$ and use
$z_2\equiv\ov t\bmod U$, where bars here denote inverses.
Then $z_1=(tz_2-1)/u$ is fixed modulo $l$. Translation
by $Av$ preserves the congruence tests and the phase.
The real window selects a single translate since $z_2/u$
cannot be integral for $u>1$. The part
of the phase of modulus $U$ is
$e(2mh\ov{lu_0}\,\ov t/U)$.
The interval on $Q(t,u)/m$ gives at most two intervals
on $t$. Completion and the Weil bound for Kloosterman
sums as in \cite[\S4]{Neighbors} cost
$\ls\sqrt{U(U,2mh)}$ per class. Partial summation costs
$\ls1$ by the scaled derivative bound. For fixed
nonzero $c_0$ of polynomial size, summing the analogous
bound with $(U,c_0)$ over the classes and $u\asw V$
costs
\[
       \ls l V^{3/2}\prod_{p\mid l}(1-p^{-1/2})^{-1}
                         \ls l V^{3/2},
\]
using $\sum_{U\le T}(U,c_0)^{1/2}\le T\tau(|c_0|)$.
Take $V=\sqrt K$ and sum on $m$ and the frequencies.

For \eqref{eq:small} and \eqref{eq:kernel} fix one
representative of each $d',n_0$ and use Cauchy's
inequality to remove $b(d',n_0)$ at cost $\ls D$ in
the square. The same completions with $V=\sqrt D$ give
\eqref{eq:small}. More precisely, replace $n_0/d'$ by
$z_2/(Au)$ in the phase of frequency $h/m$ before
Cauchy's inequality, at relative cost $\ls H^{3/2}/K$.
Extend the square to the primitive first columns and all
$A$ completions. For two lifts with indices $(m,h)$ and
$(m',h')$, use $l=A[m,m']$, with brackets denoting the
least common multiple, and
\[
            c_0=[m,m'](h/m-h'/m').
\]
If both inverse images are affine, translating the second
column by $jv$ subtracts $j$ from both coordinates. Thus
the two tests modulo $A$ select one completion if the
directions agree modulo $A$ and none otherwise. For
affine coordinate $y'$ the numerator $z_2+uy'$ is
unchanged modulo $Aum$. The same completion now applies
with this $c_0$ when it is nonzero. The off-diagonal
cost per pair is $\ls M^2D^{3/4}$, and the absolute
sum of frequency weights is $O(H)$. On equality use
\begin{equation}\label{eq:fractions}
    \sum_{\substack{m,m'\sm M\\h/m=h'/m'}} |c_h c_{h'}|\ls M .
\end{equation}
Indeed, for given $m,h$ there are $O((m,h))$ choices
of $m',h'$, and $\sum_{m\sm M}(m,h)\ll M\tau(|h|)$.
Use symmetry and $2|c_hc_{h'}|\le|c_h|^2+|c_{h'}|^2$.
For \eqref{eq:kernel} keep $t_0=n_0/d'$ exact,
using $d'=Q(v)$, $n_0=(\br v{z'}-B)/(2A)$ on the
real group. Use the kernel of Grimmelt and Merikoski
\cite[Theorem~1.1]{GK} in the form
\cite[(A.4), case~1]{Triangle}. To specify the application,
on the line modulo $Am$ take
\[
  x_{m,h}=\sum_{i\bmod m}e(hi/m)\delta_{(Ai:1)},\qquad
  y_m(\xi)=\ov{a^*(m,\xi)}\ind_{\cY_{Am}}(\xi),
\]
with inner product linear in the first entry. For given
$m,h$ the lift sum equals
\[
           e(ht_0/m)\langle\gamma x_{m,h},y_m\rangle.
\]
It is invariant under $z'\mapsto z'+A j v$, which adds
$j$ to $t_0$. Use a smooth nonnegative $f_0$ of compact
support in $(1,4)$ with $\sum_{j\in\Z} f_0(t+j)=1$.
Before expanding the square extend it to all integral
bases with weight $\psi(v/\sqrt D)f_0(t_0)$.
The smooth $\psi\ge0$ is one on the selected first columns,
supported where $Q(v)\asymp D$, $|v|\ls\sqrt D$.
One obtains it with derivatives $\ls1$ in the scaled
variables by cutting off $Q(v)/D$ and the scaled length.
The translates from different selected roots for one
form are disjoint.

Use the tensors of the displayed vectors with the
conjugates for $m',h'$, and multiply the smooth weight
by $e((h/m-h'/m')t_0)$. The action factors through
reduction modulo $A[m,m']$ and $-I$ acts trivially.
The matrix norm is $\asw\sqrt D$ since solving the two
linear equations for $z'$ gives $|z'|\ls\sqrt D$ and
$|v|\asw\sqrt D$. Insert a smooth cutoff on $z'/\sqrt D$
equal to one there. The scaled derivatives through order
ten cost $\ls(1+H/M)^{10}$, also after partition into
dyadic shells as at the end of \cite[Appendix~A]{Triangle}.
At return parameters $1,M^2$ the two sums of returns over
$m,m'$ are $\ls M^4$ and $\ls M^2$, respectively, by
the input norms and \cite[(B.2)]{Triangle} for the outputs
dominated by the isotropic indicators. Thus the discrepancy
after summing by Cauchy's inequality is
\[
          \ls H(1+H/M)^{10}\sqrt D\, M^3(1+D/M^2)^{1/4}.
\]
In the projection term a right shear of step $A$ forces
$h/m-h'/m'\in\Z$. The real integral has constant density
in $t_0$ at fixed first column. The periodization of $f_0$
kills every nonzero integer frequency. The remaining
integral is $\ls D$ and each projected matrix coefficient
is $\ls1$ by averaging the finite action, since the
output has support of size $\ls1$. Thus \eqref{eq:fractions}
costs $\ls DM$. Divide both estimates by $DM^2$ after
the initial Cauchy inequality. This proves \eqref{eq:kernel}.

\subsect{Two estimates at a Farey cut}
For $M\gg K^{1/5}$ in Type~II and $M\gg K^{1/3}$ in
Type~I, let $R$ be a positive integer with
$R/\sqrt D\ll N^{-c}$ for some fixed $c>0$.
In Type~I assume also $R^4/D\ll N^{-c}$.
Put $L_0=\min(H,Y)$.
Apart from relative errors
\begin{equation}\label{eq:clipcost}
           \ls Y^{-1/2}+H^{3/2}/M ,
\end{equation}
the bounds divided by $K$ are dyadic sums over
$P_0\le R$ in Type~II and $R/Y\le P_0\le R$ in Type~I.
For $j=1$ or $2$ of our choice the summands are
\begin{align}
  \text{II}\quad&
  \frac{P_0}R\left\{(P_0R/D+M^{-2})
  \left(M H^{2j}+M^2\sum_{v=1}^j P_0^{2v-4j}L_0^{2(j-v)}\right)
                                             \right\}^{1/(4j)},
                                                       \label{eq:fareyII}\\
  \text{I}\quad&
  \frac{P_0}R\left\{(P_0R/D+M^{-1})
 \left(\sqrt M H^j+M\sum_{v=1}^j
        P_0^{2v-4j} L_0^{j-v}Y^{(2-v)_+}\right)\right\}^{1/(2j)} .
                                                       \label{eq:fareyI}
\end{align}
These are \cite[(8.3), (8.5)]{Arcs}. We detail the
dependence on the parameters to justify using them here.

Project $\Phi$ onto the disk of radius $\sqrt Y$ pointwise
and centre the result. The change is bounded by
$(|\Phi|^2+1)/\sqrt Y$, giving the first cost in
\eqref{eq:clipcost} by \eqref{eq:dual}. The projection
is a contraction. Use the Lipschitz bound $O(H^{3/2})$
to replace $r/(md')$ by $i/m$ in the lift, at the second
cost in \eqref{eq:clipcost}. Cut the Fourier series of
the new function at $K^{10}$, obtaining $\Psi$.
The derivative before cutting has $L^2$ norm $O(H)$.
Cauchy's inequality on the tail gives uniform error
$O(HK^{-5})$, and splitting at $H$ gives
\[
  \widehat\Psi(0)=0,\quad\norm\Psi_2\le1,\quad
  \norm\Psi_\infty\ll\sqrt{L_0},\quad
                          \norm{\widehat\Psi}_1\ll\sqrt H .
\]
For $H\le Y$ one can simply use the original polynomial.
Cut at the Farey neighbours $i_0/l<z_2/u<j_0/w$
of order $R$ in $[0,A]$. Write
\[
           \gamma=g\delta,\qquad
          \delta=\detm{l}{i_0}{w}{j_0},\quad
          P_0\le\min(l,w)<2P_0 .
\]
Separate $l\le w$ and $l>w$. In the first part the
columns of $g$ have lengths $\ls\sqrt D/P_0,\sqrt D/R$,
in the second the bounds are reversed. The families
of $g,\delta$ have sizes $\ls G_0=D/(P_0R)$ and
$\ls P_0^2$. The bottom entries of $g$ are positive,
and the product determines both factors. For $b=1,2$,
write $\nu_b$ for the number of $g$ with
$g^{-1}\cdot\xi_i=Y_i$ on $b$ projective lines of
moduli $Am_i$, $m_i\sm M$, $\xi_i\in\cY_{Am_i}$.
Summing over all $m_i,\xi_i,Y_i$ gives
\[
        \sum\nu_b\ls M^bG_0,\qquad
                  \sum\nu_b^2\ls M^bG_0+G_0^2
\]
by \cite[(D.2), (D.3)]{Triangle}. These bounds use
the determinant and a resultant, and apply to the
subpower lists of forms above.

Put $L_m(y':1)=\ind_{A\mid y'}\Psi(y'/(Am))$ and zero
off the affine chart. For $\ls\sigma P_0^2$ of the
right factors take
\[
    W=P_0^{-2}\sum_{\delta} a_\delta
                       \prod_{i=1}^b L_{m_i}(\delta^{-1}\cdot Y_i)
\]
with optional conjugation on the second coordinate,
$|a_\delta|\ls1$ independent of all $Y_i$. The estimate
of \cite[(7.3)]{Arcs} reads
\begin{equation}\label{eq:moments}
 M^{-b}\sum |W|^{2j}\ls
 M^{b/2} H^{jb}\sigma^{2j}
   +M^b\sum_{v=1}^j \sigma^v P_0^{2v-4j}L_0^{b(j-v)} .
\end{equation}
For clarity, the rational functions in one coordinate
have poles $l/w$ of multiplicity $\ls1$. In the
expansion of the moment separate the frequency choices
according to their signed sums at these poles. If any
such sum is nonzero, at all simple prime factors outside
the exceptional product there is a simple pole. The
exceptional product includes $A$, the denominators,
nonzero determinants of pairs of distinct poles, and
the nonzero signed sums. It has polynomial size.
The Weil estimate used in \cite[\S7]{Arcs} gives
$\ls M^{3/2}$ after summing complete sums in absolute
value over $m,\xi$. The contribution from prime powers
of exponent at least two uses the convergent sum of
$n^{-1/2-\epsilon}$ over powerful integers, and that from
exceptional prime divisors uses the divisor bound.
The Fourier coefficients cost $O(H^j)$.

If all signed sums vanish, first group the frequencies
at each pole. Equal poles have identical first columns
and second columns differing by integral multiples of
the first. Thus the affine coordinates differ by integral
translations even at bad primes. The chart and divisibility
tests are independent of frequency. A group of $a$ factors
has frequency sum equal to the integral of a product of
translates of $\Psi$ and its conjugate. For $a=1$ the
integral is zero, and otherwise it is $O_j(L_0^{(a-2)/2})$
by the two norms. With $v$ poles this gives $\ls M^2
L_0^{j-v}$, possible only for $v\le j$. There are
$\ls(\sigma P_0^2)^v$ such tuples. Complete the lines
separately, using $xy\le(x^2+y^2)/2$ on the resulting
bounds for two lines. This proves \eqref{eq:moments}.
If $\Psi$ has coefficients of size $O(H^{-1/2})$ on
$0<|h|\le H$, the same argument allows $a_\delta$ to
depend also on the frequencies with $L_0=H$. In the
zero case there are $O_j(H^{2j-v})$ choices on one
line, as in \cite[\S7, last paragraph]{Arcs}.

For Type~II remove the second coefficient by Cauchy's
inequality at cost $\ls G_0 P_0^2$ in the square,
enlarge the square to the two matrix families, and
expand as in \cite[(8.2)]{Arcs}. Use \eqref{eq:moments}
with $b=2,\sigma=1$ and
\begin{equation}\label{eq:holder}
   \sum\nu_b|W|\le
  (\sum\nu_b)^{1-1/j}(\sum\nu_b^2)^{1/(2j)}
                                     (\sum|W|^{2j})^{1/(2j)} .
\end{equation}
Since $M G_0P_0^2=K P_0/R$, this gives \eqref{eq:fareyII}.

In Type~I keep all representatives and fix the matrix
classes modulo $2A$, with $\ls1$ choices. For fixed $g$
take $v_0=g(l_0,w_0)^t$ on the part with $Q(v_0)\sm D$,
if one exists. Then for $v=g(l,w)^t$
\begin{equation}\label{eq:polar}
 Q(v)=\frac{\br v{v_0}^2}{4Q(v_0)}
                       -\frac{\Delta_F(lw_0-l_0w)^2}{4Q(v_0)}.
\end{equation}
The second term is $o(1)$ by the fixed power margin
on $R^4/D$. Place endpoints for the integral values
$Q(v)$ at half-integers. The test becomes a bounded
linear combination of half-plane tests in $l,w$.
The smooth weight on directions has variation $\ls1$
in order of $l/w$ by the scaled derivative bound.

We use the half-plane argument of \cite[\S8]{Arcs}.
At each dyadic $J$ up to $Y$ a maximal collection
separated by $P_0^2/J$ in symmetric difference has
size $\ls J^2$. Indeed half-planes induce $O((m+1)^2)$
subsets on $m$ points by the arrangement of lines in
the two threshold-normalized coefficients. Taking a
sample of size $J N^{o(1)}$ with a sufficiently large
logarithmic factor distinguishes all separated pairs
with positive probability. Link each set to an approximation
at the preceding scale. The increments are supported
on $O(P_0^2/J)$ points. For the maximum, sum their
$2j$-th moments before taking the root. Equation
\eqref{eq:moments} gives the extra factors $J^{2-2j}$
and $J^{2-v}$, respectively. Prefixes for the variation
weight separate by the rank expansion, using the same
summable up to a logarithm majorant for all prefixes.
The last approximation error and the parts $P_0<R/Y$
cost $\ls\sqrt{L_0}/Y$. Applying \eqref{eq:holder}
with $b=1$ to the remaining parts gives \eqref{eq:fareyI}.

\section{The choice of the Farey orders}\label{sec:bounds}

\begin{proof}[Proof of Proposition~\ref{prop:forms}]
The parameter choice in \eqref{eq:Y} gives
\begin{equation}\label{eq:params}
         Y\le N^{1/24},\qquad HY\le N^{1/12},\qquad
                              H^4Y^8=N^{1/3}.
\end{equation}
We can take $Y$ larger than a fixed constant by
\eqref{eq:dual}. For $M\le Y$ multiply \eqref{eq:tiny}
by $\sqrt Y$. The two terms are
$\ls (HY)^{1/2}(Y^2K^{-1/4}+YH/K)\ll1$.
For $Y\ll M\ll K^{1/3}$ the tests on the free integer
can be separated by ranks. Thus Type~II suffices.

In \eqref{eq:small} the middle term times $Y$ is
$\ll K^{1/12+(9\cdot7/96-1)/4}=K^{-1/384}$.
In \eqref{eq:kernel} the corresponding quantity is
\[
  \ll K^{1/12}(1+K^{1/12}/M)^{10}
                          (M^3/K)^{1/4}\ll K^{-1/128}
\]
by checking the two endpoints. The other terms
are $\ll1/Y$ before multiplication.

For the rest choose $R$ to the nearest integer in
the following table.
\[
 \begin{array}{c|c|c|c}
       & M & j & R\\ \hline
 \text{II}& K^{1/5}\le M\le K^{1/3}/Y&1&Y\\
 \text{II}& K^{1/3}/Y\le M\ll K^{1/3}&2&Y^2\\
 \text{I} & K^{1/3}\ll M\ll\sqrt K\,Y^{4/7}&2&Y^{11/7}
 \end{array}
\]
The restrictions preceding \eqref{eq:clipcost} hold
with a power to spare. In particular $R^4/D\ll
K^{-1/2}Y^{48/7}$ in the last line. Also
$H^{3/2}/M\ll Y^{-1/2}$ in all three lines.

In \eqref{eq:fareyII} take $P_0=R$ by monotonicity
after raising to the power $4j$. The largest term
in the inner sum has $v=j$ since $R\gg L_0$.
Multiply the power by $Y^{2j}$. As in
\cite[\S8]{Arcs} it remains to bound
\[
 \frac M D H^{2j}Y^{4j},\qquad \frac{(HY)^{2j}}M,\qquad
         \frac{M^2}D Y^{4j-2j^2},\qquad Y^{2j-2j^2}.
\]
For $j=1$ the first three are $\ll K^{-1/3}(HY)^2$,
$\ll K^{1/6-1/5}$ and $\ll Y^{-1}$.
For $j=2$ use $M^2\ll D$, $H^4Y^8\ll K^{1/3}$
and $(HY)^4/M\ll K^{-1/3}H^4Y^5$.

For \eqref{eq:fareyI} raise to the fourth power and
multiply by $Y^2$. The terms from $\sqrt M H^2$
are largest at $P_0=R$ and bounded by constant
multiples of
\[
 K^{-1/4}H^2Y^{6/7+22/7+2},\qquad K^{-1/6}(HY)^2.
\]
Both are $O(1)$ by \eqref{eq:params}. Write $q=R/P_0$,
so $1\le q\le Y$ up to constants. The terms with
$v=2$ are
\[
          \frac MD\frac{Y^2}{qR^2},\qquad
                                      \frac{Y^2}{R^4}.
\]
The first is $\ll1/q$ since $M/D\ll Y^{8/7}$.
For $v=1$ multiply each by $L_0Yq^2/R^2$.
The resulting bounds are $\ll Y^3/R^2\ll Y^{-1/7}$
and $\ll Y^6/R^6\ll Y^{-24/7}$. This proves both
assertions.
\end{proof}

The last two restrictions on $R$ from the terms
at $H=1$, $M=\sqrt K\,Y^{4/7}$ and $P_0=R$ are
$R^2\gg Y^{22/7}$ and $R^2\ll K^{1/4}Y^{-20/7}$.
At $Y\asymp K^{1/24}$ these coincide. This accounts
for the choice of the cap in \eqref{eq:rows}.

\section{A phase at each endpoint}\label{sec:moving}

Consider the lengths
\begin{equation}\label{eq:WL}
\begin{split}
  X^{59/60}\ll N\ll X^{36/35},\quad
  A_*=\max(1,N/X),\quad W=N^{1/60}A_*^{2/5},\\
            L=Y(N,W)=N^{1/30}A_*^{-1/5}=W^2/A_*.
\end{split}
\end{equation}
Thus $A_*\ll W\ll L$ and $W\ll N^{1/36}$.
Use the data of Section~\ref{sec:lists} with
$(H,Y)=(W,L)$ and the convention on height of
Section~\ref{sec:roots}. An endpoint model is either
zero on the whole list or a function
\begin{equation}\label{eq:endpoint}
    U_*=U_0(m_0,\theta_0)\prod_i u_i^{b_i}
                   \prod_{i\in A_0}d_i,\qquad
                  |U_*|\asymp X
\end{equation}
on the selected terms. Here $b_i$ are fixed real numbers
and $A_0$ is any fixed subset of the positions. Each
$d_i$ can occur to exponent zero or one in the last
product. For instance, for $k=d_1d_2$ one may take
a multiple of either factor, even if the two factors
are both larger than $z$.

\begin{lem}\label{lem:move}
For $1\le H\le W$, $|a_h|\le1$, put $T=1+HX/N$,
or $T=1$ for the zero model. Then
\begin{equation}\label{eq:move}
 \abs{\sum_{H/2<|h|\le H}a_h
               \sum w e\big(h(r-U_*)/k\big)}
                        \ls N\sqrt{HT/L}.
\end{equation}
\end{lem}
\begin{proof}
For zero apply Theorem~\ref{th:labels} with frequency
bound $W$ and Cauchy's inequality on the block.
Otherwise normalize the left side by $\sqrt H$.
Use Section~\ref{sec:orders} at height $L$. The absolute
estimates for the discarded prime powers still apply,
since the normalized polynomial is bounded by $2\sqrt H$.
We need the bound $N/\sqrt L$ with an extra $\sqrt T$.

\subsect{Two coefficients}
In each Type~II term, before collecting factorizations
on each side, write
\[
                       U_*/k=(X/N)A_1A_2 .
\]
Each $A_i$ depends only on one side. Indeed $m_0,\theta_0$
remain together and the initial $u_i,d_i$ are products
of factors assigned to the two sides. This holds also
in the subtraction of \eqref{eq:onetwo}. Separate the
signs and remove zero labels. The product $|A_1A_2|$
is bounded above and below on the selected terms,
with no separate size restriction on either factor.

Take $\chi$ smooth of compact support on the real line,
equal to one on the possible values of $\log|A_1A_2|$.
For the appropriate sign consider
\[
      f_h(t)=\chi(t)e(\pm h(X/N)\exp(t)).
\]
The Fourier transforms have a common majorant $B_0(\xi)$
with $\int_\R B_0\ll\sqrt T$. Indeed for $T\ge2$ use
the second derivative estimate $O(T^{-1/2})$ up to a
large constant times $T$, and integrate twice by parts
beyond this range to obtain $O(|\xi|^{-2})$. For
$T\le2$ use $O((1+|\xi|)^{-2})$ throughout.

Fourier inversion at $\log|A_1|+\log|A_2|$ now leaves
a character on either side independent of $h$. Insert
these before grouping the factorizations and separate
the comparisons by ranks. At each $\xi$ use
\eqref{eq:IIb} with parameters $(W,L)$ and frequency
coefficients $a_h\widehat f_h(\xi)/\sqrt H$, of norm
$O(B_0(\xi))$. Integration gives the required bound.
This separation also treats the Type~I terms with
$L\ll M\ll K^{1/3}$.

\subsect{One free integer}
In Type~I, $d'$ is a factor in exactly one of the
original $d_i$ and in none of the $u_i$. After fixing
the outer labels we therefore have either
\[
              U_*/k=u(m,\theta),\qquad\text{or}\qquad
              U_*/k=U(m,\theta)/(md'),
              \qquad \theta=r\bmod m .
\]
We may omit empty intervals and take $|U|\ll X$ in
the second case. For $M\ll L$ use \eqref{eq:tiny}
frequency by frequency, allowing a constant phase
on each label in the first case and partial summation
at cost $O(T)$ on that label in the second. Even
this full cost is admissible since
\[
          \sqrt{WL}\, T(L^2 N^{-1/4}+LW/N)\ll1
\]
by $X/N\ll N^{1/59}$, $W\ll N^{1/36}$ and $L\le N^{1/30}$.

For $K^{1/3}\ll M\ll\sqrt K\,L^{4/7}$ take
$j=2$ and $R\asymp L^{11/7}$ as in
Section~\ref{sec:bounds}. Use the original block
without projection since $H\le W\ll L$. In the first
case of the last display for $U_*/k$, the phases
depend on $m,\xi,h$ and can be included directly in
the frequency-dependent form of \eqref{eq:moments}.
In the second case we use the argument of
\cite[\S9]{Arcs}, giving the details of the sizes.

In the part $l\le w$ of the cut use \eqref{eq:polar}
to write
\[
      Q(v)/D=(A_g l/P_0+B_g w/R)^2
                                    +O(N^{o(1)} R^4/D^2).
\]
Here $A_g,B_g\ls1$ by the bounds on the columns of $g$.
For $l>w$ interchange $P_0,R$. Choose the reference
vector $v_0$ once per $g$ independently of the outer
labels. In the phase replace $D/Q(v)$ by a smooth
function of compact support, equal to the reciprocal on
$[1,2]$, evaluated at the square in this display.
The cost divided by $K$ in the normalized sum is
$\ls\sqrt H\, T R^4/D^2\ll L^{-1/2}$
since $D\gg\sqrt N L^{-4/7}$. The half-integer
interval tests still use \eqref{eq:polar}.

Cover the two parameters $A_g,B_g$ by $\ls T^2$
squares of side $1/T$. Expand the phase on each
square in a Fourier series in the two coordinates
rescaled to unit size. Insert a fixed smooth cutoff
equal to one on the unit square and use a larger
period. All fixed order derivatives are bounded
since $hU/(mD)=O(T)$ and the arguments $l/P_0,w/R$
are bounded. The Fourier coefficients thus have
a common summable majorant. At a fixed index the
character depends on $g$, and the normalized coefficient
on the square, $m,\xi,h$ and $\delta$, independently
of the point $g^{-1}\cdot\xi$. Take the maximum over
squares as for the half-planes in Section~\ref{sec:lifting}.
This costs $\ls T^2$ in the fourth moment, hence
$\ls\sqrt T$ in the estimate. Indeed in a tuple with
all frequency sums zero at $v$ poles there are
$O(H^{4-v})$ frequency choices. After normalization
they cost $O(H^{2-v})\ll L^{2-v}$, while the other
choices cost $O(H^2)\le W^2$. The remaining bounds in
\eqref{eq:fareyI} and Section~\ref{sec:bounds} therefore
apply with $(W,L)$. This proves \eqref{eq:move}.
\end{proof}

\section{Counting roots in the original interval}\label{sec:counting}

Let the data and lengths be as in Lemma~\ref{lem:move}.
To each entry of the list assign an interval $E_0$
in $[X,2X]$, with arbitrary endpoint conventions.
Assume that the following can be done by imposing a
bounded number of further tests of the two kinds in
Section~\ref{sec:lists}, allowing bounded disjoint unions.
\begin{enumerate}
\item Select the entries with $x\in E_0$ at any fixed $x$.
\item Partition the entries with $E_0$ nonempty into
a bounded number of parts, each with a model
\eqref{eq:endpoint} for each end up to $O(1)$.
\end{enumerate}
The bounds are uniform. The two models can differ.

\begin{thm}\label{th:integer}
We have
\begin{equation}\label{eq:integer}
 \abs{\sum w\left(\#\{n\in E_0\cap\Z:n\equiv r\bmod k\}
                            -\frac{|E_0|}k\right)}
   \ls \sqrt{NX/L}=
   \begin{cases}
     N^{29/60}X^{1/2}&N\le X,\\
     N^{35/60}X^{24/60}&N\ge X .
   \end{cases}
\end{equation}
\end{thm}

\begin{proof}
We include the passage to small frequencies, following
\cite[\S10]{Arcs}. For a related discrepancy inequality
see Martin and Sitar \cite[Theorem~1.2]{MS}. The periodic
sum of the indicator of $E_0/k$ at $r/k$ gives the count.
Smooth it by a nonnegative smooth probability kernel
of radius $\omega=X^{\epsilon'}/W$, with $\epsilon'>0$
arbitrarily small. The discrepancy between these two
periodic functions is bounded by the sum of two positive
smooth bumps at the models $U_*/k$, of height $O(1)$
and width $O(\omega)$, since $1/k=o(\omega)$.
This includes singletons, and also intervals longer than
one period. The smoothed indicator has mean $|E_0|/k$.
The mean terms of the bumps cost $\ls N\omega$.
Use $|w|$ for the bumps, permissible by
Section~\ref{sec:lists}. The tails at $|h|>W$ are
negligible by choosing the order of decay large enough.

For $H/2<|h|\le H\le W$ with $H\ge N/X$, the interval
terms use the difference of the phases at the two ends
times the multiplier of the kernel divided by $2\pi\ip h$.
Replacing the ends by the models costs $O(1/k)$ per
frequency, hence $\ls W$ overall. For the bumps the
common coefficient of the model phase is $\ll1/H$ too.
Thus \eqref{eq:move} costs
\[
           \ls N\sqrt{(1+HX/N)/(HL)}\ll\sqrt{NX/L}.
\]

For $H<N/X$ use the Fourier coefficient in the form
\[
       \frac XN\int_1^2\ind_{E_0}(Xv)\frac Nk
                                         e(-hXv/k)\dd v
\]
before multiplication by the kernel multiplier.
Apply partial summation to $(N/k)e(-hXv/k)$, of size
$O(1)$ and derivative $O(1/N)$ in $k$. At any fixed $v$
both membership and a cutoff in $k$ use common tests
on the entire block. The uniform derivative bound lets
us use \eqref{eq:move} with the zero model inside the
partial summation integral. This costs $\ls X\sqrt{H/L}
\le\sqrt{NX/L}$. On the bumps $T\ll1$ and the coefficient
is $O(\omega)$, giving $\ls N\omega$ by $H\ll L$.
Now use $N/W\le\sqrt{NX/L}$ and decrease $\epsilon'$.
\end{proof}

All these estimates hold for intervals contained in
$[c_1X,c_2X]$ for fixed $0<c_1<c_2$, changing only
fixed constants. For $k\le X^{59/60}$ we will use the
elementary error $O(1)$ per entry. There are $\ls X^{59/60}$
such entries if the weights arise as above, by the
root and divisor bounds. Consequently in the range
$k\ll X^{1+\kappa}$, $0\le\kappa<1/35$, the full
error after dyadic summation is
\begin{equation}\label{eq:delta}
                      \ls X^{1-\delta(\kappa)},\qquad
                   \delta(\kappa)=(1-35\kappa)/60 .
\end{equation}
Take $m_0=1$, $d_1=p$ prime and $E_0=I$ fixed. For
intervals $J$ with upper end at most $X^{1+\kappa}$,
\begin{equation}\label{eq:largesingle}
 \sum_{n\in I\cap\Z}\sum_{\substack{p\in J\\p\mid F(n)}}1
             = |I|\sum_{p\in J}\frac{\rho(p)}p
                      +O_\eps(X^{1-\delta(\kappa)+\eps}).
\end{equation}
This proves the first assertion of Theorem~\ref{th:law}.

\section{The conditional local law}\label{sec:local}

We first prove a quantitative result with $F$ fixed.
Let $\eta>0$ and let $\cA$ be a set of ordered tuples of
$h\ge1$ distinct primes
\begin{equation}\label{eq:marked}
          p_i>X^\eta,\qquad
                k'=p_1\cdots p_h\le X^{1+\beta}.
\end{equation}
Use a bounded number of additional comparisons of monomials
in the $p_i$ with positive thresholds, with exponents chosen from a
fixed finite set. Arbitrary intervals on each prime, order
conditions and monomial comparisons between sides are allowed.
Write
\[
  W_\cA(n)=\sum_{\mathbf p\in\cA}\ind_{k'\mid F(n)},\qquad
  B_\cA=\sum_{\mathbf p\in\cA}\frac{\rho(k')}{k'} .
\]
Both are $O(1)$ with constants depending on $F,\eta,h,\beta$.
For the first use the size of $F(n)$, for the second
$\sum_{X^\eta<p\le X^{1+\beta}}\rho(p)/p\ll1$ and
multiplicativity. For a fixed nonconstant integral $P$,
squarefree over $\Q$, put
\[
 \cE(P)=\sum_z\sup_{I,\cA}
 \abs{\frac1X\sum_{\substack{n\in I\cap\Z\\Z_P(n)=z}}
           W_\cA(n)-\nu_P(z)\frac{|I|}{X} B_\cA} .
\]
The suprema are over the intervals of Theorem~\ref{th:law}
and the choices just described.

\begin{thm}\label{th:marked}
Let $0<\beta<1/35$. Then
\begin{align}
  &\cE(F)\ls X^{-\gamma}
    \quad(2\le y\le(\log X)^a,\ a>0\ \text{fixed}) ,
                                                   \label{eq:polylog}\\
  &\cE(P)=o(1)\quad(2\le y=X^{o(1)}),              \label{eq:other}
\end{align}
where $\gamma$ is given by \eqref{eq:power}.
For general fixed $P$ the first bound holds with
some positive exponent in place of $\gamma$.
\end{thm}

For a collection of several nonzero polynomials take $P$
to be the product of their distinct primitive irreducible
factors of positive degree. At each prime the root
recorded modulo $q^{v_q(P(n))}$ determines the valuations
and root labels of the individual factors, since each
valuation is at most that depth. With repeated factors or
content, this still gives the valuations of the original
polynomials by addition. We make the assertion on labels
at the depths of the distinct factors. To record a label
of a polynomial at a larger depth one would need further
digits. All observed values are nonzero for large $X$.

\subsect{Tests on small moduli}
Write $\cR_P(d)$ for the roots of $P$ modulo $d$,
$\rho_P(d)$ for their number. Let $\omega(d)$ count
distinct prime factors. For $r\in\cR_P(d)$ put
\[
  R_{d,r}(I,\cA)=\frac1X
      \sum_{\substack{n\in I\cap\Z\\ n\equiv r\bmod d}}
               W_\cA(n)-\frac{|I|}{Xd}B_\cA ,
\quad
  \cD_P(D)=\sum_{\substack{d\le D\\\pp(d)\le y}}
   2^{\omega(d)}\sum_{r\in\cR_P(d)}\sup_{I,\cA}|R_{d,r}(I,\cA)|.
\]
We take $\pp(1)=1$. For $y<X^\eta$, $D=X^\sigma$,
\begin{equation}\label{eq:rootlevel}
   \cD_F(D)\ls X^{-\delta(\beta+\sigma)}
                          \qquad(0<\sigma<1/35-\beta).
\end{equation}
Indeed, fix the choices of sets, intervals and a scalar
of modulus one separately for each $d,r$. For each tuple
the modulus is $k=dk'$. Since $(d,k')=1$, the roots
of $F$ modulo $k$ reducing to $r$ are in bijection with
the $\rho(k')$ roots modulo $k'$. In Theorem~\ref{th:integer}
take $m_0=d$, $\theta_0=r$, with the scalar times
$2^{\omega(d)}$ as coefficient and with the $h$ primes
in the $h$ positions. Restrict $m_0$ to the sum in the
definition of $\cD_F$. The tests for distinctness use
only comparisons between the positions. On all dyadic
ranges requiring that theorem $d\le X^\sigma\le N^{27/56}$.
The intervals depend on $d,r$ and the thresholds on the
other factors can depend on the same pair. Partition
the labels by the finitely many possible choices of
the exponent vectors and comparison signs. Thus
\eqref{eq:delta} with $\kappa=\beta+\sigma$ gives
\eqref{eq:rootlevel} by duality.

For general $P$ there are $\sigma,c>0$ with
\begin{equation}\label{eq:weaklevel}
                             \cD_P(X^\sigma)\ll X^{-c}.
\end{equation}
In fact first take $d=X^{o(1)}$ and any $0\le r<d$.
Write $n=r+dj$, $X'=X/d$. The polynomial $F(r+dx)$
has height $(X')^{o(1)}$ and the discriminant changes
by a square factor. For large $X$ the tuple primes are
coprime to $d$, so the root counts modulo $k'$ are
unchanged. The interval in $j$ has length $|I|/d$.
Apply \eqref{eq:delta} with $m_0=1$, length $X'$ and
a fixed $\beta'$ between $\beta$ and $1/35$.
This gives a bound $O(X^{-c_0})$ for $R_{d,r}$ for
any fixed $0<c_0<\delta(\beta')$ along every such
sequence. Thus $|R_{d,r}|\le X^{-c_0/2}$ uniformly
up to a fixed small power of $X$. Failure would give
violations with $d\le X^{1/i}$ and $X\to\infty$ as
$i\to\infty$. Since $\rho_P(d)\ls1$ for polynomially
bounded $d$, we can decrease $\sigma$ to obtain
\eqref{eq:weaklevel}. The root bound follows from
$\rho_P(q^j)=O_P(1)$, by the resultant with $P'$ and
Hensel lifting, as in \cite[\S3]{Saddle}.

\subsect{Selecting the test}
We recall the precise transfer used below. On lists
$Z_P$ let $\mu$ be the law of the uniform integer.
For a family of measures $\xi_i$ with $|\xi_i|\le\mu$,
pair each with $|b_i|\le1$ and include $(\mu,1)$.
For $d$ supported on $q\le y$ let $H_{d,r}$ be the
event of reaching the root $r\bmod d$, that is, each
depth in $d$ is attained and the residues agree there.
Then $\nu_P(H_{d,r})=1/d$. By
\cite[Proposition~11.1]{Saddle}, if $X\ge D^{24}$,
\begin{align}
 \sum_z\sup_i |\xi_i(\{z\})-b_i\nu_P(z)|
   &\ll_P s^{\kappa-1}B_\kappa(u) \notag\\
   &\quad+\sum_{\substack{d\le D\\\pp(d)\le y}}
     2^{\omega(d)}\sum_{r\in\cR_P(d)}
             \sup_i\abs{\xi_i(H_{d,r})-b_i/d} ,       \label{eq:selection}\\
 u&=\frac{\log D}{\log y},\qquad 2\kappa(e^s-1)=us,\quad s>0,
                                                        \notag\\
 B_\kappa(u)&=u^{-1/2}
    \exp\left(2\kappa\int_0^s(e^v-1)\frac{\dd v}v-us\right). \notag
\end{align}
Here $\kappa$ counts the distinct irreducible factors of
$P$ over $\Q$, $u$ is sufficiently large and
$\log y\ge C_Ps^2$ for a sufficiently large constant.
In particular $s^{\kappa-1}B_\kappa(u)=o(1)$ as
$u\to\infty$. We can increase $y=X^{o(1)}$ to at least
$\exp\sqrt{\log X}$ and project to the original list.
The sum of suprema cannot increase under this projection.

Take $\xi_i$ induced by $\ind_I(n) W_\cA(n)/C_2$ on the
uniform integer and $b_i=|I|B_\cA/(XC_2)$, with $C_2$
a common bound. For the pair $(\mu,1)$ the sum of errors
is $\ls D/X$ by counting residues. The other errors in
\eqref{eq:selection} are bounded by $\cD_P(D)/C_2$,
so \eqref{eq:weaklevel} proves \eqref{eq:other}.
For $P=F$ the first term is $B_1(u)$ and one can use
the full range in \eqref{eq:rootlevel}.
\subsect{A power saving}
Suppose $2\le y\le(\log X)^a$ for fixed $a>0$.
In \eqref{eq:selection} we now use a direct expansion
in place of its first term. On a given list define
$M=\prod_{q\le y}q^{v_q(P(n))}$, with the analogous
definition in the model. At one prime, point mass at
the observed label equals point mass at depth zero plus
the successive differences of point masses along the
path up to the observed depth. Multiply over primes,
grouping by the product $d$ of the powers used. At $d$
the term is the test $H_{d,r}$ times a signed measure
of norm at most $2^{\omega(d)}$, summed over the roots.
Here and below the norm is the sum of absolute masses.
Indeed the differences depend only on the prefix
ending at $r$, each of norm two. Thus $d\le D$ gives
the same congruence term as in \eqref{eq:selection}.

On integers the remaining norm is at most
\[
           \ind_{M>D}\sum_{d\mid M}2^{\omega(d)}
                \le\ind_{M>D}\tau(M)^2\ls\ind_{M>D},
\]
where $\tau$ is the divisor function and $M\le |P(n)|$.
For $M>D$, multiply the primes of $M$ with repetitions
up to the first $d>D$. Then $d\le Dy<X$. Counting
residues for these $d$ on integers and using the masses
$1/d$ directly for the expansion in the model bounds
the combined expected norm by
\[
   \ls\sum_{\substack{d>D\\\pp(d)\le y}}
                \frac{2^{\omega(d)}\rho_P(d)}d
   \le D^{-\lambda}\prod_{q\le y}
      \left(1+2\sum_{j\ge1}\rho_P(q^j)q^{-j(1-\lambda)}\right)
   \le X^{-\sigma\lambda+o(1)}
\]
for fixed $0<\lambda<1/\max(1,a)$, since the logarithm
of the product is $O_{P,\lambda}(y^\lambda)$.
The expected norm bounds the error after selection
because of $|\xi_i|\le\mu$ and $|b_i|\le1$.

For $P=F$ set $\sigma=\max(1,a)\gamma$, so that
$\delta(\beta+\sigma)=\gamma$. Let $\lambda$ approach
its upper limit in the last bound. This proves
\eqref{eq:polylog} by \eqref{eq:rootlevel}. For
general $P$ use \eqref{eq:weaklevel} with any admissible
$\lambda$. This finishes Theorem~\ref{th:marked}.
With $h=1$ restrict the prime to $\cP\cap J$ to obtain
\eqref{eq:law} and \eqref{eq:power}. Division by
\eqref{eq:mass}, bounded away from zero for large $X$,
gives the claimed total variation bound and proves
Theorem~\ref{th:law}.

\section{Distinguishing two prime positions}\label{sec:correlations}

We prove Theorem~\ref{th:pd}. Since all primes on the
support exceed $X^\eta$ for a fixed $\eta>0$, there
are $O(1)$ tuples per argument. In the case of continuous
$g$ we may replace $t_p(n)$ by $\log p/(2\log X)$
by uniform continuity, at total cost $o(1)$ even after
the sum over lists. Cover the support by small open boxes
with closure in the stated region. A partition of unity
and uniform approximation by finite sums of products
reduce us to a product of smooth functions supported in
one such box. For example approximate on a slightly
larger box by polynomials and multiply by a smooth cutoff
in each variable. The boxes may be taken as small as
needed around each point.

\subsect{Arithmetic in one residue}
Use first a fixed smooth function $f$ of compact support
in $(1,2)$ on $n/X$. Take $n=c+dj$ with $0\le c<d$,
$d=X^{o(1)}$. Put $X'=X/d$ and $F'=F(c+dx)$. We claim
that uniformly in such sequences,
\begin{align}
 &\sum_{j\in\Z} f((c+dj)/X)
      \sum_{\substack{\mathbf p\ {\rm distinct}\\k'\mid F'(j)}}
                     g_X(\mathbf p) \notag\\
 &\qquad\qquad =
        \frac Xd\int_\R f(v)\dd v
        \sum_{\mathbf p\ {\rm distinct}}g_X(\mathbf p)
                         \frac{\rho(k')}{k'}
          +O(X^{1-c_0}),                              \label{eq:pdres}
\end{align}
where $k'=\prod_i p_i$, $g_X(\mathbf p)=
g((\log p_i/(2\log X))_i)$ and $c_0>0$ is fixed.
All root counts at $k'$ are unchanged. In proving
\eqref{eq:pdres} use $X'$ as the length parameter,
renaming it $X$ below. The logarithmic sizes change by
$o(1)$ and the profile for $j$ is translated by $o(1)$.
Fixed margins and uniform derivative bounds are preserved.

In \eqref{eq:pd1} apply \eqref{eq:delta} with $m_0=1$
and the prime positions, by partial summation for the
smooth weights. Alternatively their values along the
primes have bounded variation as required in
Section~\ref{sec:lists}. In the remaining regions we
use \cite[Proposition~2.2]{Triangle}. We describe
the forms of that result needed here.

\subsect{The two ranges used for smooth tests}
Use a smooth multiplicative partition of unity for
each prime, with dilates of a fixed profile supported
in $(1,2)$. There are logarithmically many lengths per
prime. Write $P_i$ for these lengths and
$K=\prod_i P_i=X^{1+a}$. Here $a$ and $r_i=\log_X P_i$
can differ slightly from their centre values in
Section~\ref{sec:scope}. Put
\[
  E_k=\sum_{k\mid F'(j)}f(j/X)
              -X\int_\R f(v)\dd v\,\rho_{F'}(k)/k ,
\]
where $f$ denotes the possibly translated profile and
the sum is over integers $j$. For $a>0$, $a<1/4$,
the following two sums save a fixed power of $X$ over
$X$, with a fixed positive margin in the exponent
inequalities. All coefficient bounds may be $\ls1$.
\begin{align}
 &\sum_{m\le X^{D_*-\epsilon}}
       \alpha_m\sum_{l\ge1} V_m(ml/K) E_{ml},
                                                    \label{eq:smoothI}\\
 &\sum_{m\sm M,l\sm L_1}
       \alpha_m\beta_l E_{ml},
 \quad ML_1\asymp K,\quad a+\epsilon\le\log_X M\le b-\epsilon .
                                                    \label{eq:smoothII}
\end{align}
In \eqref{eq:smoothI} each $V_m$ is smooth on a common
compact subinterval of $(0,\infty)$, with uniform
derivative bounds $\ls1$ through every fixed order.

Here are the details concerning the weights in this
invocation. We can take nonnegative $f$ of integral one
by linearity. On the basic range of \eqref{eq:smoothI}
the proof in \cite[Appendix~B]{Triangle} applies the
kernel to each outer divisor separately and then sums
the return bounds. Replace the profile $\psi(k/K)\log k$
in that proof by $V_m(k/K)$. The real integral of the
difference still vanishes at fixed first column since
$k$ depends only on that column. The scaled derivatives
obey the same bounds. In the extension the Fourier
expansion in the four rescaled column entries of
\cite[Appendix~E]{Triangle} already allows coefficients
depending on $m$. The common majorants there use only
the derivative bounds just described. Thus dependence
of the profile on $m$ is permitted in both ranges.

In \eqref{eq:smoothII} the basic range follows from
\cite[(C.1)]{Triangle} by partial summation. The
extension of \cite[Appendices~D and E]{Triangle} uses
a smooth factor in $ml/K$ which can be taken equal
to one throughout the two ranges. In both extensions
the gain is used only on a compact subinterval of
$0<a<1/16$ or $0<a<1/25$, respectively. At the two
junctions a strict margin puts the lengths in the
basic ranges. The logarithmic number of subdivisions
and rank comparisons on two sides do not affect a
power saving.

In \eqref{eq:pd2} group exactly the indicated primes
into the short variable $m$ of \eqref{eq:smoothII}.
Distinctness within a group goes in its coefficient,
and across the groups is separated by ranks. The
divisor bound controls multiplicities. This proves
\eqref{eq:pdres} in the second region.

\subsect{When no subproduct fits}
Consider a point satisfying \eqref{eq:pd3} outside
\eqref{eq:pd2}. Rename the two indicated positions
$1,2$ and let $u$ be the product of the other primes.
At the centre we have $r_1,r_2\ge b$ and
$\sum_{\ell>2}r_\ell\le a$. Choose constants $a_1>a$
and $b_1<b$ close enough to the centre values that
throughout a small box
\begin{align}
 &\log_X u<a_1,\qquad 2a_1<b_1,\qquad
                      b_1<r_1,r_2<2b_1,\notag\\
 &\min\big((1+a+a_1)/2,\ a_1+\min(r_1,r_2)\big)<D_* .
                                                        \label{eq:pdmargin}
\end{align}
Indeed $2a<b$ for $a<1/7$. Take all inequalities
with fixed margins. We can drop the distinction between
$p_1$ and $p_2$ temporarily, using the product condition
$k'\mid F'(j)$ on the diagonal too. The extra terms
come from $p^2\mid F'(j)$ for $p>X^{b_1}$,
$p\ll X^{(1+a)/2}$. Counting roots costs
$\ls X^{1-b_1}+X^{(1+a)/2}$, including the bounded
number of choices of the other primes. The reference
costs $\ls X^{1-b_1}$ by multiplicativity. The other
primes are all smaller than $X^{b_1}$.

In the two positions use integers $j_1,j_2$ on the
same smooth supports. The single test
\[
                         P^-(j_1j_2)>X^{b_1}
\]
now imposes both primality conditions exactly, since
each integer lies strictly between $X^{b_1}$ and $X^{2b_1}$.
Apply the second stop of Section~\ref{sec:orders} to
these two positions with initial product $u$, threshold
$X^{a_1}$ and prime cutoff $X^{b_1}$. Write
$j_i=c_i l_i$, $c'=c_1c_2$ for the selected factors.
On stopping, $uc'\ge X^{a_1}$. If $c'\ge X^{a_1}$
take $m=c'$ in \eqref{eq:smoothII}. Either the first
prime sufficed or $c'<X^{2a_1}$. If $c'<X^{a_1}$
take $m=uc'<X^{2a_1}$. The final pair and the remaining
roughness tests separate as in \eqref{eq:last}.
The initial smooth factors across the two sides can
be separated by partial summation on $j_i$ and ranks,
since each has bounded variation.

For terms completed before stopping, $uc'<X^{a_1}$.
After dyadic subdivision of $c_1,c_2$ take as the free
integer the $l_i$ with larger length $P_i/c_i$ up to
a constant, decided by the dyadic lengths alone. The
outer product satisfies
\[
  m\ll uc'\min(P_1/c_1,P_2/c_2)
     \ll\min\big(\sqrt{K X^{a_1}},\,X^{a_1}\min(P_1,P_2)\big).
\]
Here the first estimate in the minimum uses the geometric
mean and $uP_1P_2\asymp K$. Hence \eqref{eq:smoothI}
applies by \eqref{eq:pdmargin}. Indeed the free integer
has only its smooth weight, with the rescaling between
$j_i/P_i$ and $k'/K$ bounded above and below by constants.
For a fixed $m$ the possible factorizations contribute
$\ls1$ such profiles. This proves \eqref{eq:pdres}
in the third region.

\subsect{From one residue to the conditional limit}
Restore the original $X$. By the sequence argument of
\eqref{eq:weaklevel}, \eqref{eq:pdres} gives a power
saving up to $d\le X^\sigma$ for some $\sigma>0$.
After decreasing $\sigma$ we can sum the normalized
errors with weights $2^{\omega(d)}$ over the roots
of $P$ modulo $d$. Use \eqref{eq:selection} as in
Section~\ref{sec:local}. The masses on integers and
in the reference are bounded by constants after taking
absolute values of all the smooth weights. The reference
sum over primes tends to $B_g$ by partial summation
in each variable and the prime number theorem in fixed
progressions. Here $\rho(k')=\prod_i\rho(p_i)$, and
omitting the coincidences in the product of the prime
sums costs $o(1)$ by summing $p^{-2}$.

For the supremum in $I$, partition $[1,2]$ into equal
cells of length at most $\epsilon$. For each cell fix
a smooth minorant of its indicator supported in its
interior with integral deficit at most $\epsilon^2$,
using $\lceil1/\epsilon\rceil$ cells. Apply the
smooth result just proved to each of these and also
to the empty tuple, the latter by ordinary counting
of residues. The uniform sum of absolute errors for
unions of full cells with the smooth minorants is
$o_\epsilon(1)$ by summing over the finite grid.
The total deficit of all minorants costs $O(\epsilon)$
by the bound on tuples. To allow two boundary cells
selected separately on each list, the mass on one cell
at state $z$ is at most $\epsilon\nu_P(z)$ plus the
error for that cell with the empty tuple. For the
indicator of the cell this last comparison follows
directly from \eqref{eq:selection}, using the residue
count with error at most one. Sum those errors over
the finite grid. This costs $O(\epsilon)+o_\epsilon(1)$
even for the state-dependent selection. Let $\epsilon$
decrease to zero.

Finally enclose a box indicator with closure in
$\mathcal U_h$ between continuous compactly supported
functions there, with integrals of their difference
arbitrarily small for the indicated density. Positivity
gives the assertion with the original normalization
$\log F(n)$ as well. This proves Theorem~\ref{th:pd}.

\section{Two cutoffs in the signed sums}\label{sec:cutoff}

Fix $F$ as in Section~\ref{sec:question}, put $m=F(n)$,
and take $f=\lambda$ or $\mu$. We give two consequences
of the estimates above. The first puts a restriction on
a free factor in a three-factor sum. The second keeps
only values made up of smaller primes, with changed
coefficients. For cancellation with an average over the
constant term in $n^2+h$ see Grimmelt, Merikoski,
Pandey and Pascadi \cite[Theorem~1.3]{GMPP} for the
M\"obius function.

\begin{cor}\label{cor:three}
For fixed $0<\kappa<1/35$, $U=(\log X)^{0.486}$ and
$R_n=e^{-U}\sqrt m$, uniformly over intervals
$I\subseteq[X,2X]$,
\begin{equation}\label{eq:three}
    \sum_{n\in I\cap\Z}f(m)
     =-\sum_{n\in I\cap\Z}\,
           \sum_{\substack{d_1 l d_2=m\\ d_1,d_2\le R_n\\
                            d_1d_2>X^{1+\kappa}}}
                         f(d_1)\mu(d_2)+o_F(X).
\end{equation}
In particular for every fixed $\eps>0$ the parameter
can be chosen so that $e^{2U}\le l\ll_F X^{34/35+\eps}$.
\end{cor}

\begin{proof}
For any $C_0>0$ and interval $J_0\subseteq[1,X^{1+\kappa}]$
we have
\begin{equation}\label{eq:two}
 \abs{\sum_{n\in I\cap\Z}
   \sum_{\substack{d_1,d_2\le C_0\sqrt m\\d_1d_2\in J_0}}
   f(d_1)\mu(d_2)
     \left(\ind_{d_1d_2\mid m}-\frac{\rho(d_1d_2)}{d_1d_2}\right)}
                         \ls X^{1-\delta(\kappa)}.
\end{equation}
Indeed, use the two positions of \eqref{eq:weights}
with $m_0=1$, ordering the two divisors and assigning
equality to one order. Intersect $I$ with
$\sqrt{F(n)}\ge\max(d_1,d_2)/C_0$. An active new end is
$\max(d_1,d_2)/(C_0\sqrt A)+O_F(1)$. The selection of
that end, nonemptiness and membership at a point all
use monomial comparisons, by monotonicity of $F$ for
large arguments. Thus \eqref{eq:delta} applies.
Replacing length by the integer count in the reference
costs $\ls1$ after summing $\rho(k)/k$ with divisor
weights. This also proves uniformity in $C_0$.

By \cite[Theorem~1.1]{Bands} the formula \eqref{eq:three}
holds with $Xe^{W_0}$ instead of $X^{1+\kappa}$, where
$W_0=\sqrt{\log X}/\log\log X$. On the interval between
these cutoffs use \eqref{eq:two} with $C_0=e^{-U}$.
The reference term is $o(X)$ by
\cite[\S2, Local densities]{Bands}, exactly as in
\cite[\S10]{Arcs}, since for fixed $n,d_1$ the allowed
$d_2$ form an interval with $d_2\gg_F e^{U+W_0}$.
This proves the formula. Its bounds on $l$ follow by
division. The earlier upper exponent was $36/37+\eps$.
Three factors near $X^{2/3}$ still satisfy the size
conditions in \eqref{eq:three}.
\end{proof}

\subsect{A truncated inverse}
Let $\ind$ denote the constant function one on the
positive integers, $*$ Dirichlet convolution, and put
\[
  S_y=\ind_{[1,y]},\qquad B_y=\ind-S_y,\qquad
  F_y=(f*\ind)* S_y^{*-1},\qquad c_j=f*\mu^{*(j-1)} .
\]
Thus $F_y$ denotes an arithmetic function, separate
from the polynomial $F$. The parameter $y$ is kept
fixed for each inversion. Let $V=\ind_{(1,2]}$ or a
smooth real function of compact support in $(1,2)$
and integral one.

\begin{cor}\label{cor:inverse}
For every fixed $0<\nu<1/35$ and $B_0>0$,
\begin{equation}\label{eq:inverse}
 \sum_n V(n/X) f(m)=
 \sum_{\substack{n\\\pp(m)\le X^{-\nu}\sqrt m}}
       V(n/X) F_{X^{-\nu}\sqrt m}(m)+O_{F,\nu,V,B_0}(X(\log X)^{-B_0}).
\end{equation}
One can omit the prime restriction. The uniform formula
of \cite[Theorem~1.2]{Plateau} holds for $0<\kappa<1/35$
with exponent
\begin{equation}\label{eq:deltas}
 \delta_V=\begin{cases}
           (1-35\kappa)/60 & V=\ind_{(1,2]},\\
           (1-35\kappa)/48 & V\text{ smooth}.
         \end{cases}
\end{equation}
The conclusions of \cite[Theorems~1.3 and 1.4]{Plateau},
under the respective hypotheses there, hold for
$\nu<1/95$ on the interval and $\nu<1/83$ for smooth
$V$, with $\nu>0$.
\end{cor}

\begin{proof}
We verify the replacement by densities required in
\cite[Proposition~3.1]{Plateau}. The expansion for
$s,t\in[X^{-\kappa},X^\kappa]$ uses
\begin{align*}
  (c_2*B_{t\sqrt m})(m)&=\sum_{q\mid m} c_2(q)\ind_{tq<\sqrt m},\\
  (c_3*B_{s\sqrt m}*B_{t\sqrt m})(m)&=
     \sum_{d<1/(st)}c_3(d)\sum_{q=dj\mid m}
                              \ind_{tq<\sqrt m<q/(ds)}.
\end{align*}
Here $q$ is an integer. In the average over $n$ replace
the divisibility condition by $\rho(q)/q$, $m$ in
the cuts by $F(Xv)$ and the normalized sum by integration
against $V(v)\dd v$. We need an error $\ls X^{-\delta_V}$.
For $q\ll X^{1-\delta_V}$ count roots directly and use
partial summation. The remaining dyadic lengths $N$
are $\ll_F X^{1+\kappa}$. In the first sum take $m_0=1$
with weight $c_2$, equal to $-2$ at primes. In the second
take $m_0=d<X^{2\kappa}$ with weight $c_3(d)$ and
one unweighted position. Active moving ends are
$tq/\sqrt A+O_F(1)$ and $q/(ds\sqrt A)+O_F(1)$.
At fixed $d$ the selection tests are intervals in $q$.
This proves the interval case by \eqref{eq:delta}.

For smooth $V$ follow \cite[\S11]{Arcs}, with frequency
bound $H_0=N^{1/36}$. We give the estimates to record
the change in the saving. In the variable $y'=n/q$
periodise the cut function $V(qy'/X)$ on the circle.
The endpoints imposed by the cuts have the form
$\xi(c'q)/q$, for $\xi$ the increasing inverse of
$\sqrt F$ and $c'=t$ or $1/(ds)$. They have derivative
$O_F(N^{-2})$ in $q$, by
$\xi(x)=x/\sqrt A-B/(2A)+O_F(1/x)$ and the differentiated
quadratic formula, since $c'q\gg X^{1-\delta_V-\kappa}$.

Smooth at radius $\omega=X^{\epsilon'}/H_0$ by a fixed
smooth kernel of mass one and vanishing moments of
orders $1$ to $J-1$, rescaled to this radius. Such a kernel
is obtained by combining $J$ distinct dilates by the
Vandermonde equations. Use two nonnegative bumps at
the possible jumps. Before division by $X$, Taylor's
theorem on the remaining translates costs
$\ls (N+X)(\omega N/X)^J$. This is negligible for
large $J$, since $\omega N/X\ll X^{\epsilon'-(1-35\kappa)/36}$.
The tails above $H_0$ are negligible by rapid decay.
The bump means cost $\ls N\omega\ll X^{1-\delta_V+\epsilon'}$.

On $H/2<|h|\le H\le H_0$ the Fourier coefficients
$b_h(q)$ of the smoothed function and each bump satisfy
\[
   \sup_q(|b_h(q)|+N |b'_h(q)|)
               \ll_{F,V} \min(X/N,1/H)+1/N .
\]
Indeed integrate the function or integrate by parts
once, also for $v V'(v)$ in the differentiated integral.
The differentiated limits cost $O(1/N)$ after
multiplication by $N$. For a bump use its width
$O(\omega)$, the bound on endpoint derivatives and
rapid decay in $H\omega$. These estimates are uniform
in $d$ when it occurs.

For the first sum, partial summation, \eqref{eq:energy}
and Cauchy's inequality give a block bound
\[
             \ls N\min(X/N,1/H)\sqrt{H/Y(N,H)}.
\]
It is largest at $H\asymp A_*=\max(1,N/X)$, with
upper bound $\ls X^{47/48}A_*^{35/48}$. In the second
sum take $d\sm M$ and apply partial summation separately
on each row. At each frequency \eqref{eq:tiny} with
that single frequency, before summation over the
polynomial coefficients, gives a cost
$\ls N(M^2N^{-1/4}+MH/N)$ after allowing $O(1/H)$
for the supremum and variation and summing $O(H)$
frequencies. The completion in Section~\ref{sec:lifting}
uses no restriction on $M$ for this bound. Since
$M\ll X^{2\kappa}$ it is
\[
       \ls X^{3(1+\kappa)/4+4\kappa}
                        +X^{2\kappa+(1+\kappa)/36}
          \ll X^{1-\delta_V}.
\]
Summing the blocks and decreasing $\epsilon'$ gives
the stated normalized error.

The remaining arguments of \cite[\S\S4,6]{Plateau}
apply unchanged. The density errors are
$\ls X^{-(1-\kappa)/2}$ or smaller. The expansion
uses $(t\sqrt m)^3>m$, and the square-divisor estimate
for the prime restriction uses $X^{-\nu}\sqrt m\gg X^{2/3}$.
For the oscillation conclusions the requirement at
$\kappa=\nu$ is $\delta_V>\nu$, giving the two ranges.
\end{proof}

For $f=\mu$ the altered coefficient is $S_y^{*-1}$.
For instance $18^2+1=5^2\cdot13$ has coefficient $-3$
at $y=14$, as in \cite[\S1]{Plateau}. Thus the support
reduction by itself gives no mean value for the sum.

\section{A lower bound on each prescribed list}\label{sec:sifted}

We turn to factors further beyond the size of the
argument. The law of Section~\ref{sec:local} gives an
asymptotic with an error summed over states. Here we
obtain inequalities on every single state of sufficiently
small product. We also increase the exponent $1.35047$
of \cite[Theorem~1.1]{Triangle} to $1.35052$. The increase
comes from removing semiprimes using the two positions
in Section~\ref{sec:correlations}.

Here allow the coefficients of $F$ in Section~\ref{sec:question}
to vary, keeping $A>0$ and the discriminant nonsquare.
For each
$p\le y$ let $\Omega_p$ be a proper set of residues
modulo $p^{h_p}$, where $1\le h_p\le h$ with $h$ fixed.
Put $\lambda_p=|\Omega_p|/p^{h_p}$ and assume
\begin{equation}\label{eq:sievedim}
  \sum_{\substack{z<p\le z^2\\p\le y}}\lambda_p\le B_0
                          \quad(z>1)
\end{equation}
for fixed $B_0$. An example is a bounded number of
forbidden classes at each prime. Use $\lambda_p=0$
and empty exclusions above $y$.

\begin{thm}\label{th:remote}
There is $\sigma>0$ depending only on $h,B_0$ such
that for all sufficiently large $T$, if $\Ht(F)\le T^\sigma$ and
\[
  1\le q\le T^\sigma,\quad 0\le c<q,\quad
  2\le y\le T^\sigma,\quad
  I\subseteq(T,2T],\quad |I|\ge T^{1-\sigma},
\]
where $q,c$ are integers and $I$ is an interval, the set
\[
   \mathcal N=\{n\in I\cap\Z:n=qj+c,\quad
           j\bmod p^{h_p}\notin\Omega_p\ \text{for all }p\le y\}
\]
is nonempty. For $5/4\le v\le1.35052$,
\begin{equation}\label{eq:remote}
 \frac{\#\{n\in\mathcal N:\pp(F(n))>n^v\}}{|\mathcal N|}
   >c(v):=0.237925-(v-5/4)-\frac34\log(1+2(v-5/4)).
\end{equation}
At $4/3$, $1.35$ and $1.35052$ the proportions exceed
$3/77$, $1/850$ and $1/100000$, respectively.

For a fixed quadratic field $\Q(\sqrt{\Delta_F})$ we
have in addition
\begin{equation}\label{eq:right}
 \frac1{850}<
 \frac{\#\{n\in\mathcal N:\pp(F(n))>n^{1.35}\}}{|\mathcal N|}
   <0.665 .
\end{equation}
The proportion of indices in $\mathcal N$ with a primitive
prime factor of $F(n)$ is less than $0.8233$.
For these two further assertions allow $\sigma$ and
the threshold for $T$ to depend on the field. Here
primitive means that the prime divides none of the
$F(j)$ for $1\le j<n$, including the indices outside
$\mathcal N$.
\end{thm}

\subsect{Lists and rough values}
Take any fixed nonconstant $P\in\Z[x]$, now allowing
repetitions. Prescribe a locally possible list $Z_P$
of depths $e_p$ and labels up to $y\le T^\sigma$, with
$q=\prod_{p\le y}p^{e_p}\le T^\sigma$. Local possibility
means that every coordinate occurs with the specified
exact valuation on $\Z_p$. The labels give $n=qj+c$
by the Chinese remainder theorem. Exclude at $p$ the
zeros of the integral polynomial
\[
                         P(qj+c)/p^{e_p}\pmod p .
\]
This polynomial is affine modulo $p$ for $e_p>0$ and
has degree at most $\deg P$ otherwise. Local possibility
rules out the zero function. Thus \eqref{eq:sievedim}
holds by Mertens' theorem with a constant depending on
$P$. We obtain Theorem~\ref{th:remote} on any such list,
and on any nonempty union of them.

For $F(n)=n^2+1$ one may instead take $n=4j+2$ and
exclude the zeros of $n(n^2+1)$ at odd $p\le T^\sigma$.
At three there is only one forbidden class, and above
three at most three. On this set both $n/2$ and
$n^2+1$ have no prime factor up to $T^\sigma$. More
than one index in $850$ has $\pp(n^2+1)>n^{1.35}$.
We do not specify $\sigma$ numerically.

The next consequence keeps all odd-prime data fixed.
It uses only a comparison of the two parities of $n$.

\begin{cor}\label{cor:sign}
For $F(n)=n^2+1$ write $D=\{\pp(F(n))>n^{1.35}\}$ and
$\lambda_y(F(n))=(-1)^{\sum_{p\le y}v_p(F(n))}$.
For some $\sigma>0$ and all sufficiently large $T$,
take $n$ uniformly in $(T,2T]\cap\Z$ and $2\le y\le T^\sigma$.
Prescribe any locally possible list at the odd primes up
to $y$ with product of the recorded prime powers at most
$T^\sigma$. Write $B$ for this event. Then for either sign
$\varepsilon_0\in\{1,-1\}$,
\[
  \Prob(\lambda_y(F(n))=\varepsilon_0\mid B,D)>\frac1{567},
 \qquad
  \Prob(\lambda_y(F(n))=\varepsilon_0\mid B,D^c)>\frac14.
\]
\end{cor}

\subsect{Reduction to a sequence}
It suffices to exclude a sequence of failures with
$T\to\infty$ and $\sigma\to0$. Then $q,y=T^{o(1)}$,
$|I|=T^{1-o(1)}$. Put
\[
 X=T/q,\quad G(j)=F(qj+c),\quad
 \Pi=\prod_{p\le y}(1-\lambda_p).
\]
The polynomial $G$ has height $X^{o(1)}$ and the same
quadratic field as $F$ at each step of the sequence. Write $A_G,\Delta_G$ for its
leading coefficient and discriminant. Let $\mathcal B$
consist of the primes with $\lambda_p>1/2$ and the
prime divisors of $2A_G\Delta_G$. Their product is
$X^{o(1)}$. Indeed there are at most $2B_0$ primes
with $\lambda_p>1/2$ in each of the ranges
\begin{equation}\label{eq:bands}
           y^{2^{-i-1}}<p\le y^{2^{-i}},\quad i\ge0 .
\end{equation}
Sum the geometric series for their logarithms.
The cost of each such prime in $\Pi$ is at worst $p^{-h}$.
The other $\lambda_p$ have sum $O(1+\log\log(3y))$.
Thus $\Pi=X^{-o(1)}$. We may enlarge $y$ to include
$\mathcal B$, with empty extra exclusions.

Let $f\ge0$ be smooth of integral one supported in $(1,2)$,
with derivatives of every fixed order $\ls1$. We take
its support at distance at least $X^{-o(1)}$ from the
ends. Such functions suffice also for intervals of
length $X^{1-o(1)}$ in the $j$ variable. Write $E(j)$
for the indicator of the exclusions being satisfied.

\subsect{A short sieve on the argument}
On $\mathcal B$ use exact inclusion--exclusion. Outside
it use the ranges \eqref{eq:bands}. Fix a large integer
$L_2$ and let $k_i=2(L_2+i)$. For $m_i$ occurring
forbidden events in range $i$ put
\[
        U_i=\sum_{l=0}^{k_i}(-1)^l\binom{m_i}{l},
             \qquad V_i=\binom{m_i}{k_i}.
\]
The upper bound for absence in the range is $U_i\ge0$
with excess at most $V_i$, by the alternating binomial
identity. For absence in all these ranges take $\prod U_i$
as upper bound and subtract $\sum_i V_i\prod_{j\ne i}U_j$
for a lower bound, by telescoping. Multiply both by
the exact indicator at $\mathcal B$.

The expanded terms have moduli dividing products of size
\[
       \Big(\prod_{p\in\mathcal B}p^h\Big)
                       y^{h\sum_i k_i2^{-i}}=X^{o(1)} .
\]
The number of terms is $X^{o(1)}$ even after expanding
sets into individual residues. Indeed a modulus fixes
its selected prime powers, and it has at most its size
in possible residues. There are $O(1+\log\log(3y))$
nonempty ranges. In the independent residue model
absence on each range outside $\mathcal B$ has
probability at least $e^{-2B_0}$, and
$\E V_i\le B_0^{k_i}/k_i!$. Thus both bounds have
expectations $\Pi(1+O_M(L_2^{-M}))$ for every fixed
$M>0$. Count residues first with $L_2$ fixed and then
let $L_2$ tend to infinity. We obtain
\begin{equation}\label{eq:countsel}
  \sum_j f(j/X)E(j)\sim X\Pi,\qquad
                   |\mathcal N|\sim |I|\Pi/q .
\end{equation}
The second estimate uses direct interval counting.
At most two endpoints outside $(X,2X]$ cost $O(1)$.

\begin{proof}[Proof of Corollary~\ref{cor:sign} given
Theorem~\ref{th:remote}]
Suppose there are failures with $\sigma\to0$, $T\to\infty$.
The list $B$ gives an odd $q$ and the exclusions at the
odd primes described above. At two we may specify either
parity of $j$, hence of $n$, at the same cost $1/2$ in
$\Pi$. By \eqref{eq:countsel} the two counts are asymptotic
to each other. The valuation at two is zero for even $n$
and one for odd $n$, so the two classes give opposite
signs. Put $l=1/850$ and $u=0.665$. By \eqref{eq:right}
the lower limits of the two conditional probabilities
in the statement are at least
\[
           \frac{l}{l+u}>\frac1{567},\qquad
   \frac{1-u}{(1-u)+(1-l)}>\frac14 ,
\]
respectively. This excludes the failures.
\end{proof}

\section{Sieving the argument and the divisor together}\label{sec:joint}

Keep the sequence and the notation of
Section~\ref{sec:sifted}. We give the changes required
in the logarithmic count of \cite{Triangle}. They concern
the interaction of an exclusion on $j$ and a divisibility
test on $k\mid G(j)$ at the \emph{same} prime. Treating
the two as independent can change the main term.

Write $\rho_G$ for the root counts and choose $1<R<2$
and a smooth nonnegative $\psi$ of compact support in
$(1,2)$ with $\sum_{l\in\Z}\psi(x/R^l)=1$ for $x>0$.
Then $\int\psi(x)\dd x/x=\log R$. Put
\begin{align*}
   &K=R^l=X^\alpha,\qquad h_K(k)=\psi(k/K)\log k,\\
   &\cA_k^E=\sum_{k\mid G(j)}f(j/X)E(j),\qquad
                  \cB_k=X\rho_G(k)/k .
\end{align*}
We will use the estimates on a block normalized by
$X\Pi\log R$, and the mesh $\log R/\log X$ in $\alpha$.
We use the original range $19/20\le\alpha\le1.356$
and also arbitrary compact subintervals of $(1,2)$.

\subsect{Which transfers are needed}
For one progression $j=r+dl$, $0\le r<d$, $d=X^{o(1)}$,
the reference for the count on this progression is
\begin{equation}\label{eq:aux}
     \frac Xd\frac{\rho_{G_{d,r}}(k)}k,\qquad
                        G_{d,r}(l)=G(r+dl).
\end{equation}
Replacing the weighted count by this expression in the
sum over $k$ with a specified weight will be called a
transfer if the error saves a fixed power of $X$.
In \cite{Triangle} use the parameter $X/d$, the polynomial
$G_{d,r}$ and the profile $f(t+r/X)$. The distance
assumption on the support keeps it inside $(1,2)$.
All exponents change by $o(1)$. The definitions of
the weights can be kept at the original scale, halving
strict margins in the estimates. In particular we use
the following facts.

\begin{enumerate}
\item On compact interiors below $5/4$ use the nonnegative
majorants on integers without divisors in the prescribed
band of \cite[\S\S3--7]{Triangle}. Their transfers follow
from the two groups of marked primes in
\cite[Lemma~3.1]{Triangle}. Keep all margins fixed
until after taking the limit in $X$.
\item The upper sieve of \cite[\S\S8--10]{Triangle}
uses the small divisor sum below $X^\kappa$, for a
small fixed $\kappa>0$, a nonnegative Rosser sum $H_1$
at higher primes, and $J_0$ equal to one or to
$1-j_0+\binom{j_0}2$ for the number $j_0$ of distinct
primes in a disjoint band. It is used for the uniform
bound \cite[(10.2)]{Triangle}, on $1+5/21<\alpha<5/4$
and above $5/4$. We will change the small divisor sum.
The count of first refusals at three subtracted in
\cite[(10.4)--(10.5)]{Triangle} is nonnegative,
including its factor $J_0$. Its transfer uses the pair
of marked primes in the Type~II range.
\end{enumerate}

Every use of a power saving on the auxiliary progressions
is uniform by the sequence argument of
Section~\ref{sec:local}. There are $X^{o(1)}$ progressions.
We do not sum qualitative asymptotic formulas over them.

For a nonnegative transferred weight $W(k)$ supported
on $P^-(k)>X^\epsilon$ for fixed $\epsilon>0$,
the root count in \eqref{eq:aux} equals $\rho_G(k)$.
Multiply the two bounds for $E(j)$ from
Section~\ref{sec:sifted} by $f(j/X)h_K(k)W(k)$
before expanding. Transfer on each progression and use
the two expectations there. It follows that
\begin{equation}\label{eq:roughtrans}
   \frac{\sum_k h_K(k)W(k)\cA_k^E}{X\Pi\log R}
       =\frac{\sum_k h_K(k)W(k)\cB_k}{X\log R}+o(1)
\end{equation}
provided the right main term stays bounded. Here first
let $X$ tend to infinity and then $L_2$ tend to infinity.
The boundedness for the weights in question is given
by \cite[\S4]{Triangle} with fixed margins, or follows
by listing the bounded number of primes and summing
the last by the ordinary prime number theorem since
$\rho_G(p)\le2$ on the support. In particular
this argument applies to the first group of majorants
and to the subtracted first refusals. Nonnegativity
is needed before expansion, and is not assumed of
the individual terms in the expansions.

\subsect{Switching on a compact subinterval of $(1,2)$}
We state the transfer on the full range needed for
\eqref{eq:right}. Wu and Peng \cite[Proposition~3.2]{WP}
use the split below on $5/4<\alpha<3/2$ for $n^2+1$.
Their Theorem~2 treats a smooth third factor with
prescribed lengths at total exponent below two. We
keep the small divisors in the switch, including the
transition where the new modulus is close to $X$.
In \cite[Proposition~9.1]{Triangle} the small divisors
were treated before switching, and the proof was given
on $5/4<\alpha<1.36$.

\begin{lem}\label{lem:switch}
Let $\alpha$ range in a compact subinterval of $(1,2)$.
On each auxiliary progression we have a transfer for
the weight
\[
       W(k)=\sum_{\substack{uv\mid k\\
                u\le X^{1/4},\ v\le X^{\alpha-1-\epsilon}}}
                                a_u b_v .
\]
Here $\epsilon>0$ is fixed and sufficiently small.
Use separate coefficients of size $\ls1$ on $u$ and $v$.
One may keep a fixed number of lists of factors on each
side, with comparisons as in Section~\ref{sec:orders}.
Require $uv$ to be squarefree on the resulting support.
For example one can compare marked primes across the two
lists to require that they be distinct. The multiple
$k/(uv)$ is unrestricted.
\end{lem}

\begin{proof}
After substitution on the auxiliary progression rename
its polynomial and length $G,X$. It suffices to
allow $u\le X^{1/4+o(1)}$ and a smaller fixed margin
for $v$. Let $0<\epsilon<1/100$ denote this margin.
In the actual count put $l=G(j)/k$. With $d=uv$
the conditions and weight become
\[
  dl\mid G(j),\qquad l\asymp A_G X^2/K,\qquad
          f(j/X)\psi(G(j)/(Kl))\log(G(j)/l).
\]
Separate the smooth weight in $\log(lK/(A_G X^2))$
by Fourier series on a fixed enlarged compact interval,
as in \cite[(9.1)]{Triangle}. Its profiles on $j/X$
have derivatives of every fixed order
$\ls(1+|i|)^{-2}$ at Fourier index $i$, by integrating
twice by parts. The powers of $l$ are placed on the
side with $vl$. Separate any comparisons by ranks.
For dyadic lengths $M\asymp vl$, $N_1\asymp u$,
$K_1=MN_1$, we have
\[
          M\ls X^{1-\epsilon},\qquad MN_1^4\ls X^{2-\epsilon}.
\]
We replace $dl\mid G(j)$ by $\rho_G(dl)/(dl)$ in
the smooth integral. For $K_1\le X^{1-\eta}$, where
$\eta=\epsilon/100$, count residues, with error $\ls1$
per pair after summing the Fourier series. For
$K_1\ge X^{1+\eta}$ use \cite[(C.1)]{Triangle} and
partial summation. The difference between the smooth
integral and smooth integer sum in the reference costs
$\ls1$ overall by the reciprocal weight.

It remains to consider $X^{1-\eta}<K_1<X^{1+\eta}$.
Here $X^{\epsilon/2}\le N_1\le X^{1/4+o(1)}$ for
large $X$. Poisson summation on the argument gives
the stated integral at frequency zero. It suffices to
retain $0<|h|\le H=X^{3\eta}$ by rapid decay.
After extracting $X/K_1$, the multiplier at
$z=dl/K_1$ is of the form
$z^{-1}\widehat f_i(hX/(K_1z))$ with $f_i$ the smooth
profile. On the fixed compact range of $z$ its derivatives
through any fixed order cost $\ls(1+|i|)^{-2}$ by
rapid decay of the derivatives of $\widehat f_i$.
Use a smooth cutoff and Mellin inversion to separate
the coefficient on $u$ from the one on $vl$.

For a single frequency, at $N_1\gg Y=K_1^{1/24}H^{-1/2}$
use \eqref{eq:IIb} with short length $N_1$,
which is $\ll K_1^{1/3}$. After division by $K_1$
this costs $\ls Y^{-1/2}$. Below $Y$ the bound
\eqref{eq:small} gives a squared cost
\[
                  \ls N_1^{-1}+H N_1^2 M^{-1/4}
                                       +H^3/K_1^2 .
\]
This completion estimate is independent of the lower
threshold on $N_1$. Since $Y\ge X^{1/25}$ and
$N_1^2 M^{-1/4}\ll K_1^{-5/32}$ for $N_1\le Y$,
both ranges cost $\ls X^{-\epsilon/4}$ before summing
the $O(H)$ frequencies. Thus the original error saves
a fixed power of $X$ throughout.

Finally use \cite[(8.2)]{Triangle} on $l$ at fixed
real argument, with length $G(j)/K$ and profile
$\psi(1/t)\log(K/t)$. Divide by $d$. In the original
reference use length $K/d$ and profile $\psi(t)\log(Kt)$.
The integrals against $\dd t/t$ are equal by inversion.
Both lengths exceed fixed powers of $X$ on our compact
range and $\sum_{u,v}|a_ub_v|/(uv)\ls1$. Thus the
local summation errors still save a power after summing
the coefficients. This gives \eqref{eq:aux}.
\end{proof}

\subsect{The small divisor sum}
Let the new forbidden event for $p<X^\kappa$ be
\begin{equation}\label{eq:union}
        D_p=\{p\mid k\}\ \cup\
                    \{j\bmod p^{h_p}\in\Omega_p\}.
\end{equation}
For $X$ large this includes all primes of $\mathcal B$.
Use exact exclusion on $\mathcal B$. Otherwise use
the upper sums of Section~\ref{sec:sifted} on
\eqref{eq:bands} and also on the corresponding ranges
with upper endpoint $X^\kappa$ intersected with
$y<p<X^\kappa$. On both families take
$L_2=\lceil\kappa^{-1/3}\rceil$. The product majorizes
$E(j)\ind_{P^-(k)\ge X^\kappa}$. In its expansion use
\[
  \ind_{D_p}=\ind_{p\mid k}+\ind_{\Omega_p}(j)
                     -\ind_{p\mid k}\ind_{\Omega_p}(j).
\]
Thus the same prime may divide the two moduli. The
squarefree divisor on $k$ is at most
$X^{O(\kappa^{2/3})+o(1)}<X^{\sqrt\kappa}$ for small
$\kappa$ and then large $X$, by summing $k_i2^{-i}$.
The argument modulus remains $X^{o(1)}$.

Group these terms first by the progression on $j$.
For each such progression the coefficients on the
small divisor of $k$ are $\ls1$, by the divisor bound
and the three choices per selected prime. This divisor
stays intact in the second group of
\cite[\S\S9--10]{Triangle}. In detail, for the uniform
bound use Type~I with exponent budget $1/4+\sqrt\kappa$.
On compact interiors above $5/4$ the two capacities for the Rosser sum are
$1/4$ and $\alpha-1-\epsilon-2\sqrt\kappa$. Adding
the small divisor to the latter permits
Lemma~\ref{lem:switch}. Below $5/4$
the second capacity in \cite[\S10]{Triangle} also
reserves $2\sqrt\kappa$. Terms with one or two marks
from $J_0$ use one of them as the Type~II variable.
The divisor supports remain below $KX^{-\epsilon'}$
for some fixed $\epsilon'>0$ with the margins fixed.
This proves transfer for the expanded upper sum times
$H_1J_0$ on each progression. It remains to evaluate
the resulting reference, including the intersections
in \eqref{eq:union}.

\subsect{One local calculation}
Take $t$ Haar uniform in $\Z_p$ and put
\[
  K_p(t)=v_p(G(t)),\qquad
  C_p=\int(K_p(t)+1)\dd t
       =1+\sum_{a\ge1}\rho_G(p^a)/p^a .
\]
In the reference divisor sum the correct joint
probability on $t$ and $e=v_p(k)$ is
\begin{equation}\label{eq:localjoint}
          C_p^{-1}\dd t\sum_{e=0}^{K_p(t)}\delta_e .
\end{equation}
To verify this, use \cite[(8.1)--(8.3)]{Triangle}
for each progression in \eqref{eq:aux}. With no condition
on $j$, the test $p\mid k$ has density $1-C_p^{-1}$.
For $j\equiv r\bmod p^a$ the local factor relative to
the initial residue of $\sum_k\rho_G(k)k^{-s}$ at $s=1$
is $p^{-a}C_{p^a,r}/C_p$, with $C_{p^a,r}$ computed
using $G_{p^a,r}$. Indeed all other Euler factors are
unchanged and the progression contributes $p^{-a}$.
With the additional test $p\mid k$, replace $C_{p^a,r}$
in the numerator by $C_{p^a,r}-1$. These are exactly
the masses in \eqref{eq:localjoint}. On composite
progressions the unit part of the step at each prime
preserves the Haar measure, so the formulas multiply
by the Chinese remainder theorem.

Excluding $D_p$ keeps only $e=0$ and leaves
\begin{equation}\label{eq:cancellation}
             \Prob(D_p^c)=\frac{1-\lambda_p}{C_p}.
\end{equation}
Thus the product of the probabilities of absence is
$\Pi\mathcal V_G(X^\kappa)$ with
$\mathcal V_G(w)=\prod_{p<w}C_p^{-1}$.
Outside $\mathcal B$ we have $C_p\le(p+1)/(p-1)$
and $\lambda_p\le1/2$. In each range of the two
families the sum of event probabilities is bounded,
by \eqref{eq:sievedim}, \eqref{eq:cancellation} and
Mertens' theorem. The product of the absence probabilities
there is bounded below by a fixed positive constant.
The factorial bounds for the upper sieve therefore
give expectation
\[
          \Pi\mathcal V_G(X^\kappa)(1+O_M(\kappa^M))
                            \qquad(M>0).
\]
On the disjoint sets of primes the expectations of
$H_1$ and $J_0$ are $O(\kappa^{-2})$ and $O(1)$.
Also $c_G\mathcal V_G(X^\kappa)\log X\ll1/\kappa+o(1)$
by \cite[\S8]{Triangle}, where $c_G$ is the residue
above. Consequently after division by $\Pi$ the
reference differs by $O_M(\kappa^M)+o(1)$ from the
reference with exact roughness in that section,
by first increasing $M$. The comparison with ordinary
integers in \cite[\S\S4,10]{Triangle} now applies to
this latter reference. The subtracted triples have
already been handled by \eqref{eq:roughtrans}.

\section{Removing the balanced semiprimes}\label{sec:removal}

Consider the measure
\[
  \nu_X^E=\frac1{X\Pi\log X}\sum_{p>X}
          \cA_p^E(\log p)\delta_{\log_X p}.
\]
Denote by $\mathcal G(\alpha)$ the upper density in
\cite[(2.7)--(2.9)]{Triangle}, including the weight
choices of its Sections~5--10. By
Section~\ref{sec:joint} the same upper density applies
to $\nu_X^E$ through $1.356$. Explicitly for every
bounded nonnegative piecewise continuous $g$ with
finitely many pieces on this range we have
\begin{equation}\label{eq:maj}
 \limsup_{X\to\infty}\int_{(1,1.356]}g\,\dd\nu_X^E
        \le \int_1^{1.356}g(\alpha)\mathcal G(\alpha)\dd\alpha .
\end{equation}
Indeed use the normalized blocks of Section~\ref{sec:joint}
on compact interiors, and the bound $8\alpha+o(1)$
of \cite[(10.2)]{Triangle}, in the same normalization,
at the junctions. Sum with mesh $\log R/\log X$.
With fixed margins let $X$ tend to infinity before
the short sieve errors tend to zero. Then remove the
margins and let the lengths of the neighbourhoods of
the junctions decrease to zero, as in
\cite[\S10]{Triangle}.

\subsect{A subtraction inside a nonnegative weight}
There is a strict improvement to \eqref{eq:maj}. For
\[
   \frac1{37}<a=\alpha-1<\frac1{30},\qquad
   D_*=\frac{4(1-2a)}7,\quad C_*=D_*-a,\quad b=2/5-2a ,
\]
the logarithmic term of \cite[(5.4)]{Triangle} can be
removed. More precisely use
\begin{equation}\label{eq:newG}
 \mathcal G_1(\alpha)=\mathcal G(\alpha)
              -\log\frac{\alpha-C_*}{C_*}
\end{equation}
on this interval and $\mathcal G_1=\mathcal G$ elsewhere.

To see this consider $k=p_1p_2$ with $p_1<p_2$ and
\[
                  C_*<t=\log_X p_1<\alpha/2 .
\]
On a compact interior, with $t$ separated from both
endpoints, the majorant in \cite[\S5]{Triangle} on
these integers has value one. Indeed both primes
exceed the top of the divisor band, have no mark
in the weight there and are the only prime divisors.
This holds with the actual margins of that majorant
when they are sufficiently small. The sizes satisfy
\[
             C_*>b,\quad \alpha-C_*<2b,\quad
                                    1/2+a<D_* .
\]
Consequently the two positions of
Section~\ref{sec:correlations} apply. Subtract a smooth
weight between zero and one supported inside the
indicated interval for $t$. It transfers with a power
saving on each auxiliary progression, since $h_K(p_1p_2)$
is just another smooth factor at the product in
\eqref{eq:smoothI}, separable by Mellin inversion in
\eqref{eq:smoothII}. For clarity, first subdivide the
two positions by smooth dyadic partitions, keeping
only $P_1P_2\asymp K$. At fixed margins the proof of
\eqref{eq:pdres} applies to these profiles, with the
factor $\log k$ and the derivative bounds $\ls1$
of the varying $f$ in the present argument.

The remaining weight is nonnegative and still majorizes
the prime indicator. Apply \eqref{eq:roughtrans} and
\cite[\S4]{Triangle} to this \emph{whole} weight.
It is in the comparison with ordinary integers that
we can now subtract the full semiprime integral, even
when the quadratic field varies. In the notation of
\cite[(4.1)]{Triangle}, taking the smooth weights to
their limit, the deduction is
\[
       \int_{C_*}^{\alpha/2}\frac{\alpha\dd t}{t(\alpha-t)}
                     =\log\frac{\alpha-C_*}{C_*}.
\]
There is no factor of two since the smaller prime is
specified. Boundary neighbourhoods in this integral
have vanishing cost. This proves \eqref{eq:maj} with
$\mathcal G_1$. The argument uses no lower estimate
for the root density at primes of a varying field.

\subsect{The numerical bounds}
Since $\alpha/2-C_*=(37a-1)/14$, use
$\log((1+x)/(1-x))\ge2x$ for $0\le x<1$.
The integrated deduction is at least
\[
    \frac{37}7\frac{30}{31}\left(\frac1{30}-\frac1{37}\right)^2
                  =\frac7{34410}.
\]
For the integral weighted by $1/\alpha-1/w_0$ with
$w_0=1.35$, multiply this lower bound by $30/31-20/27$.
Use the final two integers in \cite[\S11]{Triangle},
with their stated scale. This gives
\begin{align}
  \int_1^{5/4}\mathcal G_1(\alpha)\dd\alpha
    &\le\frac{4074186325861}{7770000000000}
                            -\frac7{34410}<0.52415,\label{eq:sumint}\\
  \int_1^{5/4}(1/\alpha-1/w_0)\mathcal G_1(\alpha)\dd\alpha
    &\le\frac{533610055027}{7770000000000}
           -\left(\frac{30}{31}-\frac{20}{27}\right)\frac7{34410}
                                                  <0.06863 . \notag
\end{align}
Above $5/4$ we obtain from \cite[(10.3)]{Triangle}
\begin{equation}\label{eq:tail}
   \mathcal G_1(\alpha)=\frac{2\alpha}{\alpha-3/4},\quad
   \mathcal L(v):=\int_{5/4}^v\mathcal G_1(\alpha)\dd\alpha
          =2(v-5/4)+\frac32\log(1+2(v-5/4)).
\end{equation}

\subsect{Total logarithmic mass}
We now show that, as in \cite[(2.6)]{Triangle},
\begin{equation}\label{eq:total}
 \nu_X^E(\R)\ge1-o(1),\qquad
             \nu_X^E(\R)=1+o(1)\quad\text{for a fixed field}.
\end{equation}
By \eqref{eq:countsel}, summing $\log G(j)$ with
weight $E(j)f(j/X)$ gives $(2+o(1))X\Pi\log X$.

For $p\le y$ and $p^l\le X^{1/2}$ sieve the other
primes as in Section~\ref{sec:sifted}, and count
simultaneously the root and the allowed residues
modulo $p^{\max(l,h_p)}$. The mass of $p^l\mid G(j)$
divided by $X\Pi$ is at most
\[
        \ll \min\left(1,\frac{\rho_G(p^l)}
                           {p^l(1-\lambda_p)}\right)+X^{-1+o(1)} .
\]
Indeed the total number of allowed root residues is
at most $\rho_G(p^l)p^{h_p}\ls1$, also if we take
$h_p=1$ for an empty exclusion. For larger powers
use the largest one below $X^{1/2}$, of size
$X^{1/2-o(1)}$, with the trivial multiplicity
$O(\log X)$. Outside $\mathcal B$ the sum of the
main bounds over $l$ is $O(1/p)$. On $\mathcal B$
use $\rho_G(p^l)\le4p^{v_p(2A_G\Delta_G)}$ from
\cite[(2.1)]{Triangle} and $1-\lambda_p\ge p^{-h}$.
The sum over $l$ is $O(1+h+v_p(2A_G\Delta_G))$.
The total logarithmic cost, still divided by $X\Pi$,
is $O(\log(2y)+\log(2|A_G\Delta_G|))=o(\log X)$.

Above $y$ and through $X^{1-\epsilon}$ the progression
counts for $p\mid G(j)$ have main densities $\rho_G(p)/p$
after the sieve on $j$, with total rounding cost
$\ls X^{1-\epsilon}$ before normalization. As before
let $L_2$ increase after counting. Up to $X^\epsilon$
use $\rho_G(p)\le2$. On the rest use
\cite[Lemma~2.1]{Triangle} with equality for the fixed
field. The cost through $X^{1-\epsilon}$ is at most
$(1+O(\epsilon)+o(1))X\Pi\log X$, and is at least
$(1-O(\epsilon)-o(1))X\Pi\log X$ for the fixed field.
For powers $p^l$, $l\ge2$, $y<p\le X^{1/6}$ count
as before up to $X^{1/2}$. The last power used is at
least $X^{1/3}$, so the remaining cost is negligible.
For $p>X^{1/6}$ use the power saving for squares in
\cite[\S3]{Triangle}, dropping $E(j)$ since
$\Pi=X^{-o(1)}$. Finally the uniform block bound gives
$O(\epsilon X\Pi\log X)+o(X\Pi\log X)$ between
$X^{1-\epsilon}$ and $X$. Let $\epsilon$ decrease
to zero. This proves \eqref{eq:total}.

\subsect{The upper tail in a fixed field}
The preceding bounds imply a domination statement on
the rest of the exponent interval. Suppose the quadratic
field is fixed, still along the sequences considered
above. On any compact subinterval of $5/4<\alpha<2$
one can use the density $2\alpha/(\alpha-3/4)$
in \eqref{eq:maj}. Indeed take $\kappa$ small in
Section~\ref{sec:joint}. With
\[
  D=1/4+\alpha-1-\epsilon-2\sqrt\kappa,\qquad z=D/2
\]
the upper Rosser constant of \cite[Lemma~10.1]{Triangle}
applies with $D/z=2$. All divisor supports remain
below $K$ by a power. Lemma~\ref{lem:switch} handles
the two capacities and passing to the limit gives
$2\alpha/(\alpha-3/4)$ as in \eqref{eq:tail}.
This upper bound on compact interiors needs no
fixed-field assumption.

For a fixed field the unweighted count of largest primes
also has no limiting atom at exponent two. To see this,
fix $0<\zeta<1/6$ and count the prime divisors of $G(j)$
in $(X^{2\zeta},X^{1/3}]$. On the interval with the
exclusions imposed this count has mean $\Lambda+o(1)$
and variance $\Lambda+o(1)$, where $\Lambda=\log(1/(6\zeta))$.
Indeed for its first two factorial moments use the short
sieve on the argument and count one or two distinct
primes by residues. At fixed sieve orders the total
rounding cost is $\ls X^{2/3}$ and the new primes
are coprime to every auxiliary modulus. By
\cite[Lemma~2.1]{Triangle} the two main terms after
normalization tend to $\Lambda$ and $\Lambda^2$ on
letting the sieve orders increase. A prime above
$X^{2-\zeta}$ leaves a cofactor at most $X^{2\zeta}$
for large $X$. Thus the count would be zero, an event
of upper limiting probability at most $1/\Lambda$ by
Chebyshev's inequality. This goes to zero with $\zeta$.
Consequently, for $5/4<v<2$,
\begin{equation}\label{eq:upperall}
 \limsup\frac{\#\{n\in\mathcal N:\pp(F(n))>n^v\}}
                   {|\mathcal N|}
   \le 2\log\frac{5/4}{v-3/4}.
\end{equation}
Use the weight $1/\alpha$ on $[v,2-\zeta]$ and pass
from a smooth minorant to the interval as below.
The exponent uses base $X$ and $n>X$.

For an improvement at $v=1.35$ we need the mass below
$5/4$ as well. If $1<v_1<v_2<36/35$,
\begin{equation}\label{eq:consumed}
           \nu_X^E((v_1,v_2])=v_2-v_1+o(1).
\end{equation}
Indeed use the upper and lower bounds on $E(j)$ from
Section~\ref{sec:sifted}. Apply \eqref{eq:largesingle}
on each progression after substitution, with a fixed
$\kappa$ strictly between $v_2-1$ and $1/35$, by partial
summation for the smooth weight and $\log p$. All
primes exceed the auxiliary moduli so the root counts
are unchanged. We obtain the assertion by the equality
case of \cite[Lemma~2.1]{Triangle}, on letting $L_2$
tend to infinity. Thus the mass above $1.35$ is at
most $34/35+o(1)$ by \eqref{eq:total}.

\begin{proof}[Conclusion of Theorem~\ref{th:remote}]
Pass to a subsequence with $v\to v_0$. For fixed
$v_0<u<1.356$ the mass above $u$ has limit inferior
at least $1-\int_1^{5/4}\mathcal G_1-\mathcal L(u)$,
by \eqref{eq:maj} with \eqref{eq:newG} and
\eqref{eq:total}. All these primes exceed $(2T)^v$
eventually, since $\log X/\log T\to1$. An index
contributes at most $(2+o(1))f(j/X)/(X\Pi)$ by the
size of $G(j)$. Choose a smooth minorant of the interval
in the $j$ variable with relative integral $1-\epsilon$
between zero and one, supported away from both ends
by fixed fractions depending on $\epsilon$, and normalize
it to give $f$. After removing at most two endpoints
this is permitted since $|I|/q=X^{1-o(1)}$.
Use \eqref{eq:countsel} and let $\epsilon\downarrow0$
and $u\downarrow v_0$. The limit inferior of the
unweighted proportion is at least
\[
       \frac12\left(1-\int_1^{5/4}\mathcal G_1(\alpha)\dd\alpha
                         -\mathcal L(v_0)\right)>c(v_0).
\]
This excludes a sequence of failures of \eqref{eq:remote}.

For the upper bound in \eqref{eq:right} take $v=1.35$
and $s=8/5$. Use the mass bound from \eqref{eq:consumed}
and $1/\alpha\le 1/s+(1/\alpha-1/s)_+$. The limit
superior of the weighted proportion is at most
\[
  \frac{34}{35s}+\int_v^s(1/\alpha-1/s)
                     \frac{2\alpha}{\alpha-3/4}\dd\alpha
          =\frac{33}{112}+\frac{17}{16}\log\frac{17}{12}<0.665 .
\]
For the unweighted proportion the deficit of the smooth
minorant costs at most $\epsilon+o(1)$ since each index
is counted at most once. Let $\epsilon$ decrease to zero.

A primitive prime at index $n$ must be at least $n$,
since otherwise it divides $F(n-p)$. It thus exceeds
$X$. Count all incidences above $X$ using the weight
$1/\alpha$ in $\nu_X^E$. In the fixed field case
\eqref{eq:total}, \eqref{eq:sumint} and \eqref{eq:tail}
give an upper limit at most
\[
  \frac{1-\mathcal L(w_0)}{w_0}+0.06863
                   +2\log(1+2(w_0-5/4))<0.8233 ,
\]
by $1/\alpha\le1/w_0+(1/\alpha-1/w_0)_+$.
The deficit of the smooth minorant costs at most
$\epsilon+o(1)$ in the proportion, counting each
index in the deficit once. Letting $\epsilon$ decrease
to zero concludes the proof.
\end{proof}

For the elementary numerical comparisons one can use
$z=(x-1)/(x+1)$ for $1\le x\le2$. The first fourteen
terms of $2\sum_{j\ge0}z^{2j+1}/(2j+1)$ underestimate
$\log x$ by at most $2z^{29}/(29(1-z^2))$.
The script accompanying this paper checks these
comparisons starting from the two integers used in
\eqref{eq:sumint}. It does not recompute the
multidimensional integrals of \cite{Triangle}.

\Needspace{8\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, bibliography,
programming and internal reviews.
No part is claimed to have been verified and understood by a human.
The file \texttt{Rootlaws.lean} checks the finite expansion and
its stopping rule, the order at a tied prime, inequalities for
the outer factor and the finite form of the local calculation
in Section~\ref{sec:joint}. The script \texttt{rootlaws\_checks.py}
tests finite instances of the sieve and checks the numerical
inequalities. These checks do not verify the analytic estimates
or the complete theorems.

\end{document}